\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Weighted counting with positive circuits and a common numerator},
 pdfauthor={William Bergamo},
 pdfsubject={Research preprint. Not peer reviewed.},
 pdfkeywords={weighted counting, positive circuits, Gibbs distributions, Newton polytopes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 005 \quad / \quad RESEARCH PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Weighted counting with positive circuits\\[3pt] and a common numerator\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 17 December 2026\par}
\end{center}
\begin{abstract}
We study sums of monomials indexed by binary witnesses. Approximating
the log sum on dyadic log weights is equivalent to approximating the
weighted count by a positive arithmetic circuit on the entire positive
orthant. The conversion preserves two precision regimes, corresponding
to decision and exact counting when applied to all polynomial-time
verifiers. A second construction fixes a polynomial before the witness
set is known. A sufficiently large power serves as the numerator for
every family with zero coordinate minima. The denominator can be made
coprime to this numerator and admits a small monotone circuit given
efficient digital evaluations. Every binary polytope in the dimension
is a Minkowski summand of the Newton polytope of the unpowered base.
\end{abstract}

\section{Weighted sums and the main results}
\label{sec:models}

With the two witnesses $10,01$, changing the prices from $(8,8)$ to
$(8,1)$ leaves the largest contribution at $8$ but changes the sum
from $16$ to $9$. An exact optimizer can miss this difference.
We ask how much information a circuit needs to retain about the
other witnesses, and how much of that circuit can be fixed before
we know which witnesses are allowed.

Take a nonempty family $F\subseteq\{0,1\}^m$. For a positive vector
$X$ and a real vector $y$, put
\[
 Z(X)=\sum_{v\in F}\prod_{i=1}^m X_i^{v_i},\qquad
 f(y)=\log_2 Z(2^y),\qquad H(y)=\max_{v\in F}v\cdot y .
\]
Powers in vector arguments act coordinatewise. We study sequences
$F=F_m$, $m\ge1$. We first make no assumption on membership in
the family. In particular we do not need an efficient algorithm
for listing its elements. When we need to display the dependence on
the family we use $Z_F=Z$, $f_F=f$ and $h_F=H$.
Write $X^v=\prod_i X_i^{v_i}$.

\medskip
\noindent\field{Digital evaluation}
On a dyadic vector $y$ with each coordinate in $[-2^L,2^L]$
and a multiple of $2^{-L}$, return a dyadic within $2^{-b}$ of
$f(y)$. The exponent $y_i$ itself is given in binary. Both
$L,b$ are positive integers. Allow a polynomial number of
output bits and explicit fractional positions.
The weighted sum itself might take exponentially many bits to
write even to modest relative accuracy.

\medskip
\noindent\field{Real evaluation}
For each $m,b$ construct a single arithmetic circuit $C$ using
positive input weights, positive constants and binary gates
$+,\times,\div$. We require
\begin{equation}\label{eq:real}
       |\log_2 C(2^y)-f(y)|\le 2^{-b}
                    \qquad\text{for every } y\in\mathbb R^m.
\end{equation}
This includes weights of arbitrarily different magnitudes, with no
separation promise between the values of any two monomials.
An additive log error $u\le1$ implies relative error at most $u$
since $2^u\le1+u$. Conversely, relative error $u\le1/2$ implies
additive log error at most $3u$ by the mean value theorem.
Thus a constant increase in $b$ suffices for either convention.
No formal degree bound is imposed.

\medskip
\noindent\field{Two precision costs}
Use either $p=2^b$ for a fully polynomial approximation scheme
or $p=b$ for polynomial cost in the number of accuracy bits.
The digital budget is polynomial in $m,L,p$ and the real budget
polynomial in $m,p$. Uniform means a deterministic polynomial-time
algorithm in the stated parameters, constructing the circuit in
the real model. In particular it must supply its constants as
positive binary rationals. Equivalently those constants can be
built from one by doubling, adding and dividing. Nonuniform
means polynomial-size circuits, Boolean in the digital model,
allowing arbitrary positive real constants in the real model.
The bounds are by a single polynomial across dimensions and
precision requests for each sequence. Ordinary unrolling of a
deterministic bit algorithm gives uniform Boolean circuits with
polynomial overhead.

\begin{theorem}[Conversion in both directions]\label{th:main}
For every sequence of nonempty binary families, digital evaluation
and real evaluation are equivalent. This holds separately at
each of the two precision costs, both uniformly and nonuniformly.
One final division suffices for real evaluation. The forward
conversion works using only digital calls at bit lengths $L$
bounded by a polynomial in $m,b$, with no dependence on the
particular real inputs.
\end{theorem}

The exact support calculation is known~\cite{Barez,Black,KKT}.
We include it because the same face updates, stopped earlier,
control the distribution of nearly optimal words in
Theorem~\ref{th:short}. A maximum alone loses this information.

\begin{theorem}[Decision and counting]\label{th:classes}
Restrict to families for which membership is decidable in
deterministic polynomial time.
\begin{enumerate}
\item $\mathsf P=\mathsf{NP}$ holds if and only if all such
nonempty families have uniform real evaluation at cost polynomial
in $m,2^b$. Already a uniform polynomial-size approximation within
any finite multiplicative factor depending only on the dimension
for each family implies $\mathsf P=\mathsf{NP}$.
\item $\#\mathsf P\subseteq\mathsf{FP}$ holds if and only if
all such families have uniform real evaluation at cost polynomial
in $m,b$. Already one guarantee of log error $2^{-m^\gamma}$ per
dimension by uniform polynomial-size circuits, for some $\gamma>0$
possibly depending on the family, suffices for this inclusion.
\item Replacing uniform circuits by nonuniform circuits gives
the same equivalences with $\mathsf{NP}\subseteq\mathsf{P/poly}$
and $\#\mathsf P\subseteq\mathsf{FP/poly}$ respectively.
\end{enumerate}
\end{theorem}

The conclusions concern the exact quantifiers in the decision
problem. In particular the first condition would give a single
deterministic polynomial-time algorithm for SAT including rejection
of invalid inputs. Conversely existence of that algorithm would
give the specified circuit construction for every polynomial-time
verifier. The theorems do not establish which of these conditions
hold. No step treats an exact counting oracle as a decision oracle
when constructing the fully polynomial scheme.

\subsection{One numerator for all witness sets}

Theorem~\ref{th:main} permits the entire circuit to depend on the
family. With a single final division, can we put all that dependence
in the denominator? We allow the power of a fixed base to depend on a
bound for the complexity of the digital calculation.

A positive polynomial has positive coefficients on its nonempty
support. A monotone polynomial circuit uses binary addition and
multiplication on variables and positive constants, allowing reuse
of intermediate results. We use binary rational constants for uniform
constructions. A family has \emph{coordinate minima zero} if each
position is zero in some member, possibly a different one for each
position. In particular this holds if $0^m\in F$.

\begin{theorem}[Uniform common polynomial]\label{th:uni}
There is a deterministic algorithm, given $m,b\ge1$, taking
time polynomial in their numerical values and returning a monotone
circuit for a positive polynomial $P_{m,b}$. For a budget $s\ge1$
let $r_0(m,b,s)$ be the explicit, polynomially bounded integer
in Section~\ref{sec:clear}. For \emph{every} $r\ge r_0(m,b,s)$
use the numerator
\[
                         P_{m,b}^{\,2^r}.
\]
It has the following properties.
\begin{enumerate}
\item For every nonempty $F\subseteq\{0,1\}^m$ with coordinate
minima zero there exists a positive polynomial $Q_F$ such that
\begin{equation}\label{eq:common}
 \gcd(P_{m,b},Q_F)=1,\qquad
 \left|\log_2\frac{P_{m,b}(X)^{2^r}}{Q_F(X)Z_F(X)}\right|\le 2^{-b}
                    \quad\text{for all } X>0.
\end{equation}
The gcd is over $\mathbb C$. Both polynomials have rational
coefficients and degree at most $2^{\operatorname{poly}(m,b,s,r)}$.
There is no size condition on $Q_F$ in this assertion.
\item The construction specifies polynomially many digital
calculations for $F$, each on polynomially many bits in $m,b$.
If supplied with Boolean circuits of size at most $s$ for these
calculations, one can produce a monotone circuit for $Q_F$ as
in~\eqref{eq:common} in time polynomial in $m,b,s,r$.
The calculations use only integer linear optimization and
bounded-input log evaluation for $F$. They are specified in
Section~\ref{sec:decoding}.
\item For a general nonempty family, write $a_F$ for its
coordinatewise minimum. The same statements hold with numerator
$X^{a_F}P_{m,b}^{2^r}$. If one drops coprimality, a single numerator
$X^{\mathbf1}P_{m,b}^{2^r}$ works for all families.
\end{enumerate}
\end{theorem}

The order of choices is important. For each dimension and precision
one first computes the base $P_{m,b}$ without knowing even the
budget $s$, let alone
$F$, its membership test or the evaluating circuits. The first
assertion includes even sets with no short descriptions. The
second assertion gives an efficient conversion when the digital
calculations are available. The parameter $s$ allows for the
depth and size of those calculations. The first assertion still
holds if $s=1$.

If two positive polynomials approximate $Z_F$ by their ratio at any
finite two-sided factor independent of prices, their coordinate
minimum exponents differ by $a_F$. Send each price separately
to zero with the others fixed at one. Thus a common \emph{coprime}
numerator for families with differing coordinate minima is
impossible. The adjustment in the third assertion accounts for
this necessary restriction.

\subsection{Two constructions and their roles}

The first proof follows a sequence of faces of the particular witness
polytope. Sections~\ref{sec:shift}--\ref{sec:exact} recover the exact
maximum. Stopping while a small residual remains gives
Theorem~\ref{th:short}, which controls the distribution of nearly tied
words. Section~\ref{sec:lift} proves both directions of
Theorem~\ref{th:main}. Section~\ref{sec:classes} proves
Theorem~\ref{th:classes}, and Section~\ref{sec:lim} extends the
conversion to bounded integer exponents.

The second proof must make the real input readable before $F$ is
specified. Sections~\ref{sec:read}--\ref{sec:decoding} produce a short
objective that works for all binary families on the same successful
trial. Sections~\ref{sec:odds} and~\ref{sec:clear} use it to approximate
the reciprocal count and clear a fixed list of rational inputs.
This proves Theorem~\ref{th:uni} and recovers the forward direction of
Theorem~\ref{th:main} for binary families. Section~\ref{sec:lower}
derives an exact support problem and a geometric consequence.

\medskip
\noindent\field{Methodology and AI assistance}
William Bergamo directed the investigation, designed and refined the
prompts, redirected the work when arguments began to repeat and requested
a broader literature review. OpenAI Astra assisted with developing the
mathematics, searching the literature, drafting the paper and writing
the tests and Lean proofs. This preprint has not been peer reviewed.
Section~\ref{sec:checksfinal} describes the partial Lean verification.

\section{Simultaneous rounding for adaptive comparisons}
\label{sec:shift}

The scale cover and count of ambiguous shifts below follow the
argument of Barez~\cite[Lemma 6.1 and Proposition 6.2]{Barez}.
We state them for bounded integer forms to use the same list of
shifts for both the exact and stopped calculations.

A circuit over maximum, addition and subtraction will be called
a tropical circuit here. We specify when constants are used.
Minimum is available by negating both arguments and the result.
Write $[z]_a=\min\{a,\max\{0,z\}\}$ for $a\ge0$. Known
integer multiples take logarithmically many gates by binary
doubling. Large integers in such formulas need only have
polynomial bit length.

\subsection{How many different scales can occur?}

Fix an arbitrary $x\in\mathbb R^r$ and an integer height bound
$B\ge1$. Consider the positive numbers $v\cdot x$ for integer
$v$ with $\|v\|_\infty\le B$. There may be a huge number of
distinct values, and their smallest positive member can be
arbitrarily small. Use
\[
     D=(2(r+1)B+1)^r,\qquad L_0=(r+1)D.
\]

\begin{lemma}\label{lem:cover}
There is a list of at most $r$ such values so that every positive
value lies between $a/L_0$ and $L_0a$ for some list member $a$.
\end{lemma}
\begin{proof}
Choose an inclusion-maximal set of values in which the larger
of any two distinct members exceeds $L_0$ times the smaller.
Maximality gives coverage. Suppose the set has $r+1$ members
represented by rows $v_i$. There is a nontrivial integer relation
among these rows with coefficients of absolute value at most $D$.
Indeed take all linear combinations with integer coefficients from
zero through $D$. There are $(D+1)^{r+1}$ choices, and at most
\[
 \big(2(r+1)BD+1\big)^r
 \le \big((2(r+1)B+1)D\big)^r=D^{r+1}
\]
possible resulting vectors. Subtract two equal combinations.
Apply the relation to $x$ and take the largest value with
nonzero coefficient. Its contribution has magnitude at least
this value, while all other contributions together have magnitude
at most $rD/L_0$ times it. This is impossible.
\end{proof}

\begin{lemma}[One list for all comparisons]\label{lem:shifts}
Take a power of two $C>4L_0^4$ and shifts $\rho_t=C^{-t}$ for
$1\le t\le2r^2+1$. For any fixed $x$, at most $r^2$ of these
shifts admit any pair of positive values $a,b$ as above with
\[
                           \rho_t/2\le a/b\le2\rho_t .
\]
\end{lemma}
\begin{proof}
Assign $a,b$ to a pair of list members of Lemma~\ref{lem:cover}.
The ratio differs from the ratio of these members by a factor at
most $L_0^2$ in either direction. Thus two shifts using the same
pair are within a factor $4L_0^4$ of one another. Each ordered
pair accounts for at most one shift.
\end{proof}

The assertion first fixes the shifts. For \emph{every} input,
a strict majority of shifts work for \emph{all} bounded integer
forms simultaneously. In particular the forms tested in a
calculation may depend on previous answers and on the shift used.
There is no need to take a union bound over the paths. The bit
lengths of $C^t$ are polynomial in $r,\log(B+1)$ when the first
permissible power of two is used.

\subsection{Boolean calculations at a variable scale}

For an amplitude $M>0$ represent a Boolean bit by zero or $M$.
Use minimum and maximum for AND and OR and $M-a$ for NOT.
A bounded real $u$, $|u|\le M$, can be selected by a bit $a$ using
\[
                  [u]_a-[-u]_a .
\]
This gives $u$ on a true bit and zero otherwise. To multiply
$u$ by an integer given by bits, first select $u$ for each digit
and only then use binary doubling and addition. One may use
separate nonnegative and negative magnitudes and subtract.
If the amplitude changes to $M'\le K M$ for a fixed positive
integer $K$, transmit each bit $a$ as $\min\{M',Ka\}$. Every
operation has the claimed meaning for genuine bits. If $M=0$,
Boolean calculations at that amplitude produce zeros and
the selector is zero for every $u$.

For a real value $u$ with $|u|\le M$ and an integer $Q\ge1$
we need an integer $w$ with $|w-Qu/M|\le2$. On trial $t$ compare
$Qu/M$ to $j+\rho_t$ for integer $j$. Use the following output
at amplitude $M$, where $D_t=C^t$
\begin{equation}\label{eq:comparator}
                  \big[\,2(D_t(Qu-jM)-M)\,\big]_M .
\end{equation}
Suppose $Qu-jM$ and $M$ are bounded-height integer forms on the
given $x$. If $Qu-jM\le0$, the result is zero. On a shift
without the ambiguity of Lemma~\ref{lem:shifts}, a positive
ratio $(Qu-jM)/M$ is below $\rho_t/2$ or above $2\rho_t$.
The result is always the correct Boolean comparison.
The choice of $j$ in a binary search can itself be supplied by
bits at amplitude $M$, using the preceding multiplication rule.
Use endpoints $-Q-1,Q+1$ for $j$ and return one more than the
last integer whose threshold was exceeded. Then $|w|\le Q+1$
and the error bound holds. Using $Q+2$ throughout as a bound
will suffice. We will also use this rule at unit amplitude for
bounded $u$ with a correspondingly enlarged interval of $j$.
Only the product $jM$ uses a variable bit selection in
\eqref{eq:comparator}.

Run an entire computation separately at each shift and take
the median of the final answers by a fixed comparison sort.
If every good trial gives the desired value, the median is
exact. If good trials all lie in a prescribed interval, the
median lies there as well. Bad trials need only be defined.
All maximum, addition and subtraction gates are defined on
arbitrary real arguments.

\section{Integer information about a face}
\label{sec:projection}

Write $\mathcal F(z)=\{v\in F:z\cdot v=H(z)\}$
for the vertices on an exposed face, where $z\in\mathbb Z^m$.
A face in the construction is identified by its set of points.
Its direction space $W$ is the span of $v-p$ for $v$ on the
face, for any one fixed member $p$. All basis differences used
below have entries in $\{-1,0,1\}$. Put $A=m!$ and choose
\[
             J=(4A)^{\lceil\log_2(A+1)\rceil+5}.
\]

\subsection{Access with an integer objective}

Suppose we can evaluate $H$ on integer vectors. An optimizer on
an integer objective $z$ is obtained from the value on
$2^m z+(2^{m-1},\ldots,1)$. The nonnegative remainder modulo
$2^m$ spells a maximizing word. To optimize $w$ on $\mathcal F(z)$,
optimize $\Lambda z+w$ on $F$, with
$\Lambda>m\|w\|_\infty$ integral. A loss of one in the first
integer score cannot be compensated by the second. These
operations use only polynomially many additional bits.

We will use small integer vectors spanning the orthogonal
complement of any space $U$ given by $j$ independent differences.
They can be taken to have entries of magnitude at most $A$.
Indeed in the $j$ equations for orthogonality choose $j$ pivot
columns with nonzero determinant. For each free coordinate in
turn put that determinant in the coordinate, make the other free
ones zero, and solve for the pivots. The resulting coordinates
are signed determinants with entries of magnitude at most one.
These vectors span by their free coordinates. Include both signs.
For $j=0$ use the signed unit vectors. Starting with one point
$p$ on a face, repeatedly maximize each such signed normal
relative to $p$, for the span of differences obtained so far.
A positive value gives a new independent difference. When no
positive value occurs, the entire face lies in the affine space
found. This computes a basis of its direction space with
polynomially many calls. In particular we can start with $z=0$.

\subsection{An integer projection by a short list of minors}

\begin{lemma}\label{lem:projection}
Given a matrix $D$ of independent difference columns spanning $W$,
one can construct in deterministic polynomial time an integer
matrix $P_W$ with entries of magnitude at most $J$, having image
$W$ and restricting to the identity on $W$.
\end{lemma}
\begin{proof}
For rank zero take the zero matrix. Otherwise let the rank be
$r$. For an ordered list $I$ of $r$ row indices let $E_I$ select
those rows. For each nonsingular $D_I=E_I D$ put
\[
   d_I=\det D_I,\qquad C_I=\operatorname{adj}(D_I)E_I.
\]
We have $C_I D=d_I I_r$. Each entry of $DC_I$ is zero or an
$r$-row minor of $D$ up to sign. Indeed it replaces the indicated
row of $D_I$ by a row of $D$ and expands the determinant there.

Start with one nonsingular minor by elimination. Maintain a
list of such minors, their positive greatest common divisor
$g$, and a B\'ezout combination $C=\sum_I c_I C_I$ with
$CD=g I_r$. If $DC/g$ is integral, it has the required image
and fixes all columns of $D$. Otherwise take an entry of $DC$
not divisible by $g$. Some corresponding entry of a listed
$DC_I$ is not divisible by $g$. The row replacement thus gives
a new nonsingular minor. Append it and update the combination
by the extended Euclidean algorithm. Each update reduces $g$
by at least a factor two.

Initially $g\le A$. There are at most $\lceil\log_2(A+1)\rceil$
updates. Each combines the old matrix with one new $C_I$ using
coefficients of magnitude at most $2A$, since both input integers
have magnitude at most $A$. Each entry of a $C_I$ is bounded
by $A$ by cofactor expansion. The stated $J$ therefore bounds
all output entries, including the final multiplication by $D$.
The number of entries, the determinant computations and all
bit lengths are polynomial in $m$.
\end{proof}

The projection need not be orthogonal. Two properties matter.
The residual $d=P_W^{\mathsf T}y$ agrees with $y$ on all differences
in $W$. If a later space $U$ is contained in $W$, then
\begin{equation}\label{eq:nestedproj}
       P_U^{\mathsf T}d=P_U^{\mathsf T}y ,
\end{equation}
since $P_W P_U=P_U$. This lets a circuit form the next residual
from the current one, even when the original objective is
arbitrarily large compared with the current residual.

\section{Dropping a dimension without breaking ties}
\label{sec:step}

Let $R$ be the first power of two greater than
$100(m+1)^6 A^2(J+1)$ and put $Q=R^{m+3}$. They have polynomial
bit lengths. Take a current face $F_0=\mathcal F(z)$ and its
direction space $W$, with $d=P_W^{\mathsf T}y$ and $M=\|d\|_\infty>0$.
Let $w\in\mathbb Z^m$ satisfy
\begin{equation}\label{eq:rough}
             \|w-Qd/M\|_\infty\le 2 .
\end{equation}

\begin{lemma}\label{lem:step}
Using only $z,w$ and integer optimization over $F$, a deterministic
polynomial calculation finds a new integer objective exposing
a proper subface $F_1$ of $F_0$, a point $p\in F_1$ and a
basis of its direction space $U$. Every point dropped has original
score at least $M/Q$ below the maximum on $F_0$. In particular
all maximizers of $y$ on $F_0$ remain. Moreover
\[
             \|P_U^{\mathsf T}y\|_\infty\le M/R^2 .
\]
Each update to the exposing objective adds at most a polynomial
in $m$ to its bit length, independently of the size of the real
objective.
\end{lemma}
\begin{proof}
Maximize $w$ on $F_0$ and take a maximizing point $p$.
Write $\ell(v)=w\cdot(p-v)$ for the integer loss.
Start with $U=0$. At dimension $j$ put $D_j=R^{j+1}$.
For every signed normal $a$ of the spanning list for $U^\perp$
from Section~\ref{sec:projection}, maximize
\[
                 (w+D_j a)\cdot(v-p)
                      \qquad(v\in F_0).
\]
If any maximum is positive, append that maximizing difference
$v-p$ to the basis of $U$ and restart at the new dimension.
Otherwise stop. A positive value requires $a\cdot(v-p)>0$,
so the difference is independent. Also $\ell(v)\le mA D_j$
for this added point. At termination, with $j=\dim U$,
\begin{align}
  |w\cdot u|&\le mA R^j &&\text{for each selected difference } u,
                                              \label{eq:in}\\
  \ell(v)&\ge D_j &&\text{if }v\in F_0,\ v-p\notin U .
                                              \label{eq:out}
\end{align}
The second assertion holds because some signed integer normal
has scalar product at least one with any such difference.

Any vector in $U$ with coordinates bounded by $J$ is a linear
combination of the selected differences with coefficients of
magnitude at most $AJ$. Use Cramer's rule with a nonsingular
minor of the selected columns. The denominator is a nonzero
integer, and each determinant in the numerator has only one
column bounded by $J$, the others bounded by one.
Hence the absolute value of its pairing with $w$ is at most
\[
                  E_j=jmA^2 J R^j.
\]
In particular $\|P_U^{\mathsf T}w\|_\infty\le E_j$ and
$mE_j<D_j/10$.

If $U=W$, this bound applies also to the columns of the original
$P_W$, whereas $P_W^{\mathsf T}d=d$ and~\eqref{eq:rough} give
\[
                   \|P_W^{\mathsf T}w\|_\infty\ge Q-2mJ.
\]
This is impossible for $j\le m$. We have strict dimension loss.
For $w'=w-P_U^{\mathsf T}w$ the pairing with every difference
in $U$ vanishes. On $v-p$ outside $U$ it is at most
$-D_j+mE_j<0$ by~\eqref{eq:out}. Thus $w'$ exposes on $F_0$
exactly $F_1=F_0\cap(p+U)$. This contains $p$ and each point
added in the calculation. Its direction space is precisely $U$.

Use the new integer objective $\Lambda z+w'$ with
$\Lambda=1+m(1+mJ)(Q+2)$. This suffices for the priority of $z$
because $\|w'\|_\infty\le(1+mJ)(Q+2)$, proving the bit bound.
The trial objectives for the normal tests have polynomial
additional length by the same reasoning.

For every excluded point $v$ we have
\[
          y\cdot(p-v)=d\cdot(p-v)
                \ge (M/Q)(D_j-2m)\ge M/Q .
\]
Finally~\eqref{eq:nestedproj} and~\eqref{eq:rough} give
\[
        \|P_U^{\mathsf T}y\|_\infty
            \le (M/Q)(E_j+2mJ)\le M/R^2 ,
\]
where $E_j+2mJ\le R^{m+1}$. This proves all assertions.
\end{proof}

\section{An exact circuit for the maximum}
\label{sec:exact}

\noindent The following is the binary case of the exact support results
of Barez~\cite{Barez}, Black et al.~\cite{Black} and
Kolman et al.~\cite{KKT}.

\begin{theorem}[Exact support, binary case]\label{th:exact}
There is a fixed polynomial $q$ such that a Boolean circuit for
$H$ on integer objectives of $q(m)$ bits per coordinate suffices
to construct a constant-free tropical circuit for $H$ on
\emph{all} real objectives. Construction time and size are
polynomial in $m$ and the supplied circuit size.
\end{theorem}
\begin{proof}
Compute one representative $p_0$ of $F$ and a direction basis
for $F$ as in Section~\ref{sec:projection}. These are static
data independent of $y$. Start the running answer at $p_0\cdot y$,
and use the initial projection to form $d$ and $M$ by integer
linear operations, absolute values and maxima. Zero is available
as $y_1-y_1$. The exposing objective starts at zero.

At each step store the current exposing objective, representative
and direction basis in bits of amplitude $M$. Form the rounded
$w$ by~\eqref{eq:comparator}. Run Lemma~\ref{lem:step} in
Boolean gates at that amplitude, including the integer
optimization calls. This can be done by unrolling the bit
algorithm with the supplied Boolean circuit as a subroutine.
The number of steps is limited to $m$ since each genuine step
lowers dimension. The bounds on all bit lengths, including the
successive objectives, are therefore polynomial in $m$ alone.
Choose $q$ above the bound for all optimization calls including
those for lexicographic recovery. There is no recursive increase
of the required input length to the supplied circuit.

For the old representative $p_0$ and the new point $p$ add
\[
                            d\cdot(p-p_0)
\]
to the running answer. This uses only selection of the bounded
coordinates of $d$ by bits at amplitude $M$. Since the difference
lies in $W$, the answer changes from $p_0\cdot y$ to $p\cdot y$.
Update $d$ using $P_U^{\mathsf T}d$ by signed digit selection,
again with inputs of magnitude at most $M$. Compute the new
amplitude $M'$ and pass bits of the updated state by
$a\mapsto\min(M',a)$ using the contraction in Lemma~\ref{lem:step}.
This exact accounting is useful when $M'$ is positive but
arbitrarily small. Trying to reselect the original $y_i$ by these
smaller bits would have no such guarantee.

If $M=0$, all points of the current face tie. All further
corrections, residuals and bits are zero because they use inputs
$d_i=0$ and bits at amplitude zero. We still use the same
fixed number of stages. On a correct trial the final representative
therefore attains the true optimum, including when there are
arbitrarily many maximizers.

To justify correctness of the trials, take $x=y$ in
Lemma~\ref{lem:shifts}. Before any ambiguity, $d_i$ is an integer
linear form of height at most $J$ by~\eqref{eq:nestedproj},
and $M$ is one of these forms up to sign. Thus every comparison
uses forms of height at most $(2Q+3)J$, also for later choices
of $w$ in a binary search. This bound is fixed before $C$ and
the shifts are chosen. Induction shows that the strict majority
of good trials have exact Boolean bits at every positive amplitude.
The median is exactly $H(y)$. Even the largest multiplier $C^t$
has polynomial bit length. This proves the circuit and construction
claims.
\end{proof}

In the other direction any tropical circuit of this type can be
evaluated on $L$-bit integer inputs by ordinary Boolean circuits
of polynomial size. The maximum absolute value can at most double
at a gate, so integer bit length increases by at most one per gate.
Together these facts recover the integral binary case of the
support criterion of~\cite{KKT}. The proof above uses neither
lattice basis reduction nor an algorithm for solving linear
programs.

\section{Replacing an unbounded objective by a short one}
\label{sec:finite}

Let
\[
  \mu_y(v)=\frac{2^{v\cdot y}}{\sum_{w\in F}2^{w\cdot y}},\qquad
  D(y)= f(y)-H(y)
       =\log_2\sum_{v\in F}2^{v\cdot y-H(y)}.
\]
We have $0\le D(y)\le m$. We use total variation distance
$\|\mu-\nu\|_{\rm TV}=\frac12\sum_v|\mu(v)-\nu(v)|$.

\begin{theorem}\label{th:short}
Given integer optimization as in Theorem~\ref{th:exact},
with a sufficiently large polynomial input length,
there are tropical circuits with constants zero and one which
on $y\in\mathbb R^m$ output $2(m+1)^2+1$ lists of real numbers.
For a strict majority of lists the entries are exactly bits.
They encode dyadic vectors $y'$ of bit length polynomial in
$m,b$ satisfying
\[
      |D(y')-D(y)|\le 2^{-b-4},\qquad
      \|\mu_{y'}-\mu_y\|_{\rm TV}\le 2^{-b-4}.
\]
The same lists satisfy both inequalities. The good lists may
depend on $y$. Size and construction cost are polynomial in
$m,b$ and the supplied digital optimization circuit size.
\end{theorem}

\begin{proof}
Put
\[
   B_0=m+b+10,\qquad T=Q B_0,\qquad
   p_0=b+10+\lceil\log_2(m+1)\rceil,\qquad q_0=2^{p_0}.
\]
Run the preceding procedure with amplitude $M=\max(1,\|d\|_\infty)$
and the additional real input $x_{m+1}=1$ for the scale argument.
Use one common shift for an entire trial.
At each stage use the face reduction only if
\[
                         M>T(1+\rho_t).
\]
Otherwise keep the state fixed. Test this by the bit at amplitude
$M$ given by
\[
                  [\,8(D_t(M-T)-T)\,]_M .
\]
On a good trial, if $M>T$ then $(M-T)/T$ is below $\rho_t/2$
or above $2\rho_t$. The former gives zero. In the latter range
$D_t(M-T)-T\ge D_t(M-T)/2$, and the displayed value saturates
at $M$ by $D_t\ge1$ and $D_t(M-T)>2T$.
If $M\le T$ the result is zero.

All genuine steps therefore have $M=\|d\|_\infty$ and drop
only points with original gap at least $B_0$. Keeping the
state fixed uses ordinary Boolean selection for the discrete
data. For the residual one may select the old or the new
projection matrix in bits before applying it to $d$, using
the identity matrix when keeping the state. Use a fixed
polynomial clock with arbitrary default Boolean answers for
unused calls. The new amplitude is at most the old one.
After $m$ stages either the test has stopped the process or
the direction space is zero. In both cases $M\le 2T$ on
a good trial.

Pass discrete data to unit amplitude by $a\mapsto\min(1,a)$.
Round the final residual to a dyadic $e$ with
$\|e-d\|_\infty\le 2/q_0$ by comparing $q_0d_i$ with $j+\rho_t$
at unit amplitude over $|j|\le 2Tq_0+2$. These comparisons
use~\eqref{eq:comparator}. For the entire trial the integer forms
in Lemma~\ref{lem:shifts} have bounded height, for example
\[
           (2Q+3)J+2T+q_0(J+2T)+10.
\]
This covers the stop test, the comparisons at every active stage
and the final rounding. The fixed height has polynomial bit length
and does not depend on $C^t$. Thus the majority guarantee holds
simultaneously for all operations on the good trials.

Let $F_*$ be the final face, exposed by the accumulated integer
objective $z$. In bits form the dyadic vector
\[
            y'=L_*z+e,\qquad
            L_*=B_0+m(2T+1)+1 .
\]
Every point outside $F_*$ loses at least $B_0$ under $y'$ because
the integer loss for $z$ is at least one, and the loss from
the $e$ part in either direction is at most $m(2T+1)$.
Under $y$ the same lower bound on the gap holds by the history
of deletions. On $F_*$, scores for $y$ differ by a common
constant from those for $d$, and scores for $y'$ by a common
constant from those for $e$. This uses the residual identity
also if the procedure stopped early.

For either objective the discarded probability is at most
$2^{m-B_0}$, since the retained sum after maximum normalization
is at least one. Removing the outside points changes $D$ by
at most $2^{m-B_0}/\ln2$ and the law in total variation by at
most $2^{m-B_0}$. On the retained face the change from $d$ to
$e$ changes each score by at most $2m/q_0$. The change in $D$
is at most $4m/q_0$ since both the log sum and the maximum change
by at most the largest individual change. The ratio of any two
corresponding conditional probabilities is bounded in both
directions by $2^{4m/q_0}$, so the total variation change is at
most $2^{4m/q_0}-1\le4m/q_0$. The resulting sums of errors are
smaller than the claimed bounds.
\end{proof}

This finite replacement also controls expectations of every
function $F\to[0,1]$ simultaneously. It does not require the
circuit to identify which lists are good. For any one scalar
observable admitting accurate digital evaluation, a median
after that evaluation suffices.

\section{Converting between bits and positive real gates}
\label{sec:lift}

\subsection{The forward direction}\label{sec:forward}

We first recover exact integer optimization from digital log
evaluation. For an integer vector $z$ and $a=2m+4$,
\[
                 aH(z)\le f(az)\le aH(z)+m .
\]
An answer of absolute error at most $1/2$, divided by $a$ and
rounded to the nearest integer, gives $H(z)$. Thus all the
preceding constructions apply. Obtain $H(y)$ exactly by
Theorem~\ref{th:exact}. On each list from Theorem~\ref{th:short}
use Boolean gates at unit amplitude to compute
$f(y')$ within $2^{-b-5}$ and $H(y')$ exactly. The latter uses
integer optimization after multiplying by the common dyadic
denominator. All the digital calls are for polynomial input
lengths in $m,b$. One can pad these lengths to a fixed bound.
For bad lists, the Boolean circuit unrolled in minimum, maximum
and subtraction still defines a real output.

In bits subtract the two values, clip to $[0,m]$ and round to
$b+5$ fractional places. Convert this output to a single real.
For a true unit bit its contribution of weight $2^{-j}$ is the
minimum of the bit and that dyadic constant. Use doubling for
integer places. Take the median across lists and add $H(y)$.
The total error is at most
$2^{-b-4}+2\cdot2^{-b-5}=2^{-b-3}$.
This constructs a tropical circuit for an additive approximation
of $f$, using only small dyadic constants besides zero and one.

\medskip
\noindent\field{Lifting the circuit}
Regard the tropical wires as base-two logarithms. Addition and
subtraction become multiplication and division. In place of
$\max\{\log_2 A,\log_2 B\}$ use the logarithm of
\begin{equation}\label{eq:smooth}
                   \frac{A^{P+1}+B^{P+1}}{A^P+B^P}.
\end{equation}
For $A\ge B>0$ the relative shortfall from $A$ is
$(1-u)u^P/(1+u^P)\le1/(P+1)$ for $u=B/A$. For $P\ge2$ the
log error is at most $3/P$. A power of two $P$ takes only
$O(\log P)$ gates. A tropical constant $c\in[0,1]$ is supplied
by a positive rational approximation to $2^c$.

For a tropical circuit of size $s$, suppose each lifted constant
and each maximum contributes log error at most $\delta$ on
exact operands. A maximum is 1-Lipschitz in the sup norm,
and a sum or difference is 2-Lipschitz. Thus the log error
after depth $s$ is at most $2^{s+1}\delta$. Use
$\delta=2^{-s-b-5}$ and $P=2^{s+b+8}$. This is a uniform
estimate across the entire positive orthant. In particular
one need not simulate discrete branches reliably after lifting.
The estimate applies to the whole fixed tropical circuit.
The constants can be produced with polynomial bit complexity
as detailed below.

All positive divisions can be cleared internally, keeping a
pair of positive polynomials for each gate. For example, when
adding $A/B$ and $C/D$ use $(AD+BC,BD)$, and for division
use $(AD,BC)$. Sharing of the two polynomial outputs of each
gate keeps the overhead linear. This gives one final division
and proves the forward direction of Theorem~\ref{th:main}.

\subsection{Bit calculations used in both directions}\label{sec:bitops}

We give details to account for large exponents. A logarithm of
a positive rational given in binary can be computed to $t$
fractional places in polynomial time in $t$ and its description
length. Remove a power of two to reduce to $[1,2]$ and use
\[
       \ln(1+x)=2\sum_{j\ge0}\frac{z^{2j+1}}{2j+1},
              \qquad z=\frac{x}{2+x}\le\frac13,\quad 0\le x\le1 .
\]
The tail after $k$ terms is at most $3\cdot3^{-(2k+1)}$.
This also gives $\ln2>1/2$ and permits conversion to base
two with constant guard precision. To compute $2^u$ for
$0\le u\le1$ use the Taylor series for $\exp(u\ln2)$.
On $[0,1]$ the tail after $k$ terms is at most $3/k!$.
The input error in the exponential is amplified by at most
three. A linear number of terms in $t+1$ suffices for both
series and the rational calculations have polynomial bit length
by adding the lengths of the individual numerator and denominator
products. For an exponent of polynomial numerical magnitude
split off the integer part and allow that many additional
guard places if necessary. These procedures give prescribed
absolute errors by rounding a few places later.

For arbitrary dyadics $a,b'$ with large integer parts one can
compute
\[
    \mathcal L(a,b')=\log_2(2^a+2^{b'})
       =\max\{a,b'\}+\log_2(1+2^{-|a-b'|})
\]
to absolute error $2^{-t}$ with $t$ output fractional places.
When the gap exceeds $t+4$, the correction is below $2^{-t-3}$.
Otherwise the exponent in the correction has polynomial
numerical magnitude, so the preceding calculation applies.
Use enough guard places for error below $2^{-t-2}$ before the
final rounding. This costs polynomial time in the input bit
lengths and $t$, including when $\max\{|a|,|b'|\}$ is exponential.

\subsection{The converse, including unbounded real constants}

Take a positive circuit for accuracy $b+2$ and let $s$ bound
its depth. Use $t=s+b+8$ fractional bits and put $e=2^{-t}$.
For uniform circuits we may simply compute all gate logarithms,
using addition and subtraction for products and quotients and
$\mathcal L$ for sums. If a positive rational constant has
description length at most $U$, its log has magnitude at most
$U$. At depth $j$ the true magnitudes are bounded by
$2^j(2^L+U+1)$ since $\mathcal L$ lies between the larger
operand and that operand plus one. Thus only polynomially
many bits are needed. Errors are bounded by the recurrence below.

For nonuniform circuits even real constants of unbounded magnitude
are allowed. For the value $A_g$ of a gate $g$, instead evaluate
\[
             \ell_g(y)=\log_2\frac{A_g(2^y)}{A_g(\mathbf1)}.
\]
At inputs these are the $y_i$ or zero. At products and divisions
use addition and subtraction. At a sum of gates $i,j$ use
\[
       \mathcal L(\ell_i+\log_2 p_i,\ell_j+\log_2 p_j),
       \qquad p_i=\frac{A_i(\mathbf1)}
                          {A_i(\mathbf1)+A_j(\mathbf1)}
\]
with $p_j$ defined symmetrically. Since $p_i+p_j=1$, the
result lies between the two normalized child logarithms.
Consequently all normalized values have magnitude at most
$M=2^s(2^L+1)$.

Take $K=2M+t+4$. Give as advice the graph, each log weight
clipped below at $-K$ and rounded to $t$ fractional places,
and the output offset $\log_2 C(\mathbf1)$ rounded to the same
precision. The offset lies in $[-1,m+1]$ by the guarantee at
the all-ones input. For exact normalized children, replacing
each $p_i$ by $\max\{p_i,2^{-K}\}$ adds at most $2^{1+M-K}$
to a sum of magnitude at least $2^{-M}$. The change in its
logarithm is at most $2^{2+2M-K}\le e$. The clipped weights
need not be renormalized. The dependence of $K$ on $t$ allows
an accuracy request of arbitrary length even for a fixed
circuit depth.

The function $\mathcal L$ is 1-Lipschitz in the sup norm by
monotonicity and simultaneous translation. Rounding the two
log weights adds at most $e$ to the error at the gate, and
evaluating $\mathcal L$ adds at most $e$ more. With $E_j$
the maximum error through depth $j$ we may use
\[
           E_0\le e,\qquad E_{j+1}\le2E_j+3e,\qquad
           E_s\le4\cdot2^s e.
\]
This covers direct uniform evaluation as well. The original
accuracy $2^{-b-2}$, the gate error and the offset rounding
together cost less than $2^{-b}$. All advice and bit operations
have polynomial length since even $K$ has $O(s+L+\log(t+1))$
bits. This completes Theorem~\ref{th:main}.

\section{Decision, witness counts and precision}
\label{sec:classes}

We prove Theorem~\ref{th:classes}. We use $\#\mathsf P$ for
counts of binary witnesses of a prescribed polynomial length
under a deterministic polynomial-time predicate. Padding an
encoding with a required zero suffix preserves its count.

\subsection{Digital evaluation from decision or counting}

Let $F_m$ have polynomial-time membership. Under any of the
hypotheses $\mathsf P=\mathsf{NP}$, $\mathsf{NP}\subseteq
\mathsf{P/poly}$ or the corresponding exact counting inclusions,
we have integer optimization in the respective model.
Use binary search on the integer objective with an existential
threshold test. For a dyadic $y$, clear a common power of two
to get $H(y)$ exactly. All integers involved have polynomial
description length. The nonuniform version can use the same
circuit for a padded threshold query at every step.

Put $B=m+b+10$, and consider the sum with its maximum removed
as a scale,
\[
                     S=\sum_{v\in F_m}2^{v\cdot y-H(y)}\ge1 .
\]
For each $v\in F_m$ compute an integer $w(v)$ in $[0,2^B]$
within two of $2^{B+v\cdot y-H(y)}$. Use zero if the gap below
the maximum exceeds $B+1$. Otherwise the exponent has polynomial
numerical magnitude and the procedures of Section~\ref{sec:lift}
suffice. Use $2^B$ on a maximizer. Then
\[
        T=\sum_{v\in F_m}w(v),\qquad
                   |2^{-B}T-S|\le2^{m+1-B}=2^{-b-9}.
\]
It suffices to approximate $\log_2 T$ to error $2^{-b-3}$ and
use $H(y)+\log_2 T-B$. The change due to rounding the summands
is at most $3\cdot2^{-b-9}$ in the logarithm.

This $T$ counts pairs $(v,i)$ with $v\in F_m$ and $0\le i<w(v)$.
Use $B+1$ bits for $i$ and call the length of the pair $q$.
With $H(y)$ supplied as part of the instance, this is a
polynomial-time predicate. Under the exact counting inclusions
compute $T$ itself, then its logarithm as before. In the
nonuniform setting this is composition of polynomial-size circuits.
All requested input and witness lengths can be padded to fixed
polynomial bounds using the explicit precision budget in unary.

\medskip
\noindent\field{The approximate calculation}
We give the decision-based argument explicitly. It uses the
hashing method of approximate counting~\cite{Stock}.
For a nonempty set $\mathcal A$ of $Q$-bit words, ask for
each $a=0,\ldots,Q+1$ whether some $Q+1$ binary linear maps
to $a$ bits isolate every member at least once. Here isolation
of $u$ by $h$ means that no different member has image $h(u)$.
With the maps fixed, failure has an existential certificate
consisting of a member $u$ and one distinct competitor to $u$
for each map. A competitor may serve several maps. Thus
$\mathsf P=\mathsf{NP}$ suffices to answer the outer existence
question as well. If $\mathsf{NP}\subseteq\mathsf{P/poly}$,
hardwire the polynomial-size circuit for the inner failure
test at a padded length. Its negation with the instance
substituted is a Boolean circuit in the map bits. Feed its
description to a polynomial-size circuit for circuit
satisfiability, obtaining the same outer test. This explains
the second quantifier in the nonuniform case.

If $|\mathcal A|\le2^{a-1}$, the maps exist. For a fixed
member and one uniformly random matrix, the collision probability
is at most $(|\mathcal A|-1)2^{-a}\le1/2$. Take the matrices
independently and sum over at most $2^Q$ members.
Conversely successful maps imply $|\mathcal A|\le(Q+1)2^a$,
since the first isolating map index and its image identify the
member. Therefore the smallest accepted $a$ exists and satisfies
\[
                 a-2\le\log_2|\mathcal A|\le a+\log_2(Q+1).
\]
The lower bound uses the preceding failure when $a>0$ and
nonemptiness otherwise.

Apply this to the $d$-fold Cartesian power of the set of pairs
counted by $T$, where
\[
             d=2^{\,2b+10+2\lceil\log_2(q+1)\rceil},
             \qquad Q=dq .
\]
Membership is checked separately in each factor.
The estimate $a/d$ for $\log_2 T$ has error at most
\[
          \frac{2+\log_2(dq+1)}d\le 2^{-b-3}.
\]
For example, the numerator is at most $2b+14+3\log_2(q+1)$
and $d\,2^{-b-3}\ge128\cdot2^b(q+1)^2$. The matrices, tests
and scan of candidate lengths cost polynomial time or size
in $m,L,2^b$. This is the fully polynomial digital approximation
scheme. Theorem~\ref{th:main} now gives all the asserted
positive circuits in the forward directions.

\subsection{Why any finite factor gives decision}\label{sec:finitefactor}

If a single positive circuit for a fixed family has output within
a finite two-sided multiplicative factor of $Z$ everywhere,
take at each gate the limit
\[
          \lim_{t\to\infty}\frac1t\log_2 A_g(2^{ty}).
\]
Positive constants become zero, variables become their coordinates,
products and quotients become addition and subtraction, and sums
become maxima. For a sum the log of the sum differs from the
larger log by at most one. These observations prove existence
of the limits by induction over the gates. The output limit is
$H(y)$ because $t H(y)\le f(ty)\le t H(y)+m$ and the log of
the approximation factor is independent of $t$. We obtain an
exact tropical circuit without using or reading the magnitudes
of the constants. Polynomial-time constructibility is preserved.
The same reasoning would require only $o(t)$ log error on
each fixed ray for each dimension.

Let $V(x,r)$ be any polynomial-time verifier on $n$-bit inputs
and $a(n)$-bit witnesses. Take an increasing polynomial witness
length by requiring any extra bits to be zero. At dimension
$m=n+a(n)+1$ define the family
\begin{equation}\label{eq:code}
 F_m=\{0^m\}\ \cup\
      \{(z,r,1):|z|=n,\ |r|=a(n),\ V(z,r)=1\}.
\end{equation}
Use just the dummy at unused dimensions. This is a uniform
nonempty family with polynomial-time membership. For a given
$x$ use the objective $y$ with first coordinates $J(2x_i-1)$,
zero on the witness, and $J$ at the last flag, with $J=m+5$.
For $D=J(|x|_1+1)$ every real witness word scores
$D-J\,\operatorname{dist}(x,z)$, and the dummy scores zero.
Here $\operatorname{dist}$ is Hamming distance. Thus $H(y)=D$
precisely when $x$ has a witness. Integer evaluation of the
tropical circuit gives the decision conclusion in the uniform
or nonuniform model as appropriate.

\subsection{How far the exact counting converse goes}

Write $K$ for the number of witnesses of $x$. With the same
code and objective,
\[
         2^{f(y)-D}=K+\eta,\qquad
                          0\le\eta\le 2^{m-J}=1/32 .
\]
An evaluation of $f(y)$ within $2^{-m-5}$ introduces at most
$1/32$ additional absolute error in this scaled sum since
it is at most $2^m$. The exponent is between $-D-1$ and
$m+1$. We can exponentiate to absolute error $1/16$ by the
bit calculations of Section~\ref{sec:lift}. Rounding to the
nearest integer recovers $K$, including when $K=0$.
This proves the counting conclusion given the high-precision
circuits.

For the assertion about one accuracy per dimension, use a
single padded verifier \emph{before} obtaining its $\gamma$.
It accepts inputs of the form $1^n0x0^j$ with $|x|=n$,
of total length $N\ge2n+1$. Its witness has length $a(N)$,
with zeros required after the first $a(n)$ bits, and the
original predicate is used on $x$ and this prefix. Reject
malformed inputs. Apply~\eqref{eq:code} to this one verifier.
After obtaining $\gamma>0$, choose a fixed integer $c\ge1$
with $c\gamma\ge1$. On the original input take
$N=(2n+a(n)+12)^c$ with the corresponding padding.
At $m=N+a(N)+1$ the promised log error is at most
$2^{-a(n)-12}$. The circuit evaluation procedure of
Section~\ref{sec:lift} can use this single circuit with
desired error $2^{-a(n)-6}$. The scaled sum for this input
is at most $2^{a(n)}+1/32$, so the same rounding recovers
the original count. The padding exponent is fixed for the
predicate and the cost remains polynomial. This finishes
Theorem~\ref{th:classes}.

\section{Finite distortion and bounded integer exponents}
\label{sec:lim}

\medskip
\noindent\field{Finite factor for one family}
The calculation also shows exactly when a fixed sequence can
be approximated within some finite factor. It suffices to have
efficient integer linear optimization on that sequence.
Apply Theorem~\ref{th:exact} and lift just the support circuit
to log error at most one. Since $0\le f-H\le m$, this gives
factor $2^{m+1}$. The converse is the gatewise limit. Across
all polynomial-time verifiers, the decision equivalence then
supplies inverse-polynomial relative error. For a single
sequence the stronger approximation requires the corresponding
digital information in Theorem~\ref{th:main}.

\medskip
\noindent\field{Bounded integer exponents}
Theorem~\ref{th:main} also holds for a nonempty
$F\subseteq[-U,U]^m\cap\mathbb Z^m$, with $U\ge1$ a supplied
binary bound and budgets polynomial also in $\log_2(U+1)$.
Negative exponents are implemented by positive division. We give
the parameter changes to clarify the dependence on binary length.
Let $L_1=2U$, $a=2U+1$ and $N=m\lceil\log_2 a\rceil$.
The number of points is at most $2^N$. To recover an optimizing
point, perturb the objective $z$ to
$a^m z+(a^{m-1},\ldots,1)$. Add the offset
$U\sum_{j=0}^{m-1}a^j$ to the answer and take the nonnegative
remainder modulo $a^m$. Its digits encode the coordinates
increased by $U$. The low digits span at most $a^m-1$ so
priority is preserved.

Use $A=m! L_1^m$ and the same formula for $J$ as in
Section~\ref{sec:projection}. The determinant, cofactor,
normal and projection estimates still hold by the determinant
expansion. Enlarge the lower bound on $R$ by $(L_1+1)^2$.
The selected differences in~\eqref{eq:in} have pairing at
most $mL_1 A R^j$ and one can use
$E_j=jmL_1 A^2 J R^j$. Then $mL_1 E_j<D_j/10$ and
$E_j+2mJ\le R^{m+1}$ as before. The rounding loss in the
test for dropped points is at most $2mL_1$ in place of $2m$.
Scale priorities for integer objectives by using
$mL_1$ in place of $m$ in the domination bound.
The telescoping update uses bounded integer coefficients of
magnitude at most $L_1$ by signed digit selection. The initial
representative uses fixed signed integer weights.
This proves the integral support construction even if some of
the listed points are not vertices.

For the bounded-bit replacement use $B_0=N+b+10$,
$p_0=b+10+\lceil\log_2(mU+1)\rceil$ and
$L_*=B_0+mL_1(2T+1)+1$. The Lipschitz bounds for the log sum
and support are now $mU$. Use $2N+4$ for the multiplier
in recovering integer optimization, and $N$ in place of
the log cardinality bound throughout the digital evaluation.
All heights still have polynomial bit length.
For the normalized circuit converse the input coordinates
are unchanged and only the output offset bound increases
from $m+1$ to $N+1$.

\section{Reading the input before the family is known}
\label{sec:read}

We now turn to Theorem~\ref{th:uni}. In Section~\ref{sec:finite}
we could adapt each face to the set $F$. That dependence would
also enter the polynomials used to represent the calculation.
Here we keep the real part of the construction fixed. The digital
part may still use the family. We again write $f_F$ and $h_F$ to
make the distinction explicit.

Following the exact optimization method of Barez~\cite[Sections 3--6]{Barez},
a first circuit reads the logarithms of the prices and supplies
bits at a succession of scales. At each scale some additional
comparisons between possible witnesses can be settled.
The circuit supplying the bits is independent of the family.
An integer projection also supplies real numbers on the current
scale for updating the value of a chosen witness.

A second circuit uses those bits to decide which changes to
make. We can do this by a full truth table, or by a small Boolean
circuit when we have one. To make both methods fit \emph{the
same} polynomial, we replace the bits by pairs of nonnegative
numbers that sum to one. The two methods agree to high accuracy
on the inputs that matter. The second method can use independent
copies of bits at different gates. It does not have to compute a
sum over all consistent gate assignments.

There is a risk in this substitution. For the two witnesses
$10,01$ at log prices $(t,t)$, independently combining a zero
from each witness could give $00$. Its reciprocal weight exceeds
the correct scale by a factor $2^t$. A fixed error probability
would be unacceptable. We therefore apply the bit calculations
only to changes of value on the current scale. Errors in the
bits are exponentially small in that same scale.
Finally all the arithmetic that depends on the family uses
addition and multiplication of a fixed list of rational functions.
A single common factor clears those functions for every permitted
calculation.

Our integer directions and projected residuals follow the flag
construction of Barez~\cite[Sections 3--5]{Barez}. We need two
additional controls for weighted sums. We stop once a short
residual suffices to approximate the remaining weights, and
we maintain a second projection to evaluate changes of score
at the scale of the current stage.

We use fresh local parameters for this construction. In particular
$L$ now bounds a simultaneous approximation denominator. Put
\[
  \eta=2^{-b-12},\quad B=m+b+16,\quad
  \epsilon=\frac1{8m},\quad L=2^{m(m+1)}(8m)^m,\quad D=16mL .
\]
The following well-known simultaneous approximation result
is the only algorithmic number theory input. By
Lenstra, Lenstra and Lov\'asz~\cite[Proposition 1.39]{LLL},
from a rational $m$-vector $\alpha$ we can compute in polynomial
time integers $r\in\mathbb Z^m$, $1\le\lambda\le L$
with $\|r-\lambda\alpha\|_\infty\le\epsilon$.
The stated $L$ is a loose upper bound for this $\epsilon$.
The algorithm will receive only explicitly rounded rational
inputs. The use of short integer directions to resolve
comparisons is related to the construction of
Kolman, Kore\v cek and Tiwary~\cite{KKT}.

\subsection{Two projections with different purposes}

Maintain a list of independent integer rows, forming a matrix
$R$. Write $W=\ker R$, and let $\Pi_W$ be orthogonal projection
onto $W$. Initially the list is empty. Maintain
\[
 d=\kappa\Pi_W y,\qquad \kappa\in\mathbb Z_{\ge1},\qquad
 M=\max(1,\|d\|_\infty).
\]
Initially $d=y$ and $\kappa=1$. On a continuing step, $M>1$,
use a rational $\alpha$ with denominator $D$ and
$\|\alpha-d/M\|_\infty\le 2/D$. Obtain $r,\lambda$ as above.
Then
\[
           \|r-\lambda d/M\|_\infty\le1/(4m),\qquad
           \|r\|_\infty\le L+1.
\]
We have $r\cdot(d/M)>0$ because the main term is at least one
and the error at most $1/4$. Thus $r$ is independent of the
previous rows. For every $v\in W\cap\{-1,0,1\}^m$ with
$r\cdot v\ne0$, its integer magnitude is at least one. Hence
\begin{equation}\label{eq:decisive}
 \operatorname{sign}(y\cdot v)=\operatorname{sign}(r\cdot v),
 \qquad |y\cdot v|\ge M/(2\kappa L).
\end{equation}
This holds simultaneously for all such $v$ and uses
$d\cdot v=\kappa y\cdot v$.

Append $r$ and call the new matrix $R'$ and kernel $W'$.
With $G=R'R'^{\mathsf T}$ and $g=\det G$ use the integer update
\[
 d'\,=\big(g I-R'^{\mathsf T}\operatorname{adj}(G)R'\big)d,
 \qquad \kappa'=g\kappa .
\]
The matrix is $g\Pi_{W'}$, so nesting of the spaces gives the
invariant. Its entries have magnitude at most $g$. Throughout
the computation
\[
  1\le g\le G_* = m!\big(m(L+1)^2\big)^m,\qquad
  \kappa\le\kappa_* = G_*^m,\qquad M'\le mG_*M .
\]
The bound on $g$ follows by determinant expansion. At most $m$
rows can be appended.

For changes of value we separately require a vector agreeing
with $y$ on $W$ \emph{without} the multiplier $\kappa$.
Choose an integer projection $P_W$ onto $W$, fixing $W$
pointwise. There is a common bound $J$ on its entries, of
polynomial bit length in $m$. For completeness, solve $Rz=0$
for a basis by putting an invertible pivot determinant at one
free coordinate at a time and zero at the other free coordinates.
The integer basis matrix $C$ has entries bounded by
$A_0=m!(L+1)^m$. For $a$ basis columns, all its square minors
and the needed cofactors are bounded by $A=m! A_0^m$.
Lemma~\ref{lem:projection} applies with these
minor bounds. One can use
\[
                       J=(4A)^{\lceil\log_2(A+1)\rceil+5}.
\]
In brief, combine adjugates of selected $a$-row minors with
the corresponding row selectors into a matrix $C'$ satisfying
$C'C=g_0 I_a$, where $g_0$ is their positive greatest common
divisor. If $CC'/g_0$ is integral, it is the desired projection.
Otherwise a row replacement in a selected minor gives a new
determinant not divisible by $g_0$. This follows by expanding the
offending entry of $CC'$ in the adjugate combination.
A B\'ezout update at least halves $g_0$, starting at most $A$,
with coefficients at most $2A$ in magnitude. This proves the
bound and polynomial cost. Use the zero matrix in dimension
zero and the identity initially.

Maintain
\begin{equation}\label{eq:second}
     u=P_W^{\mathsf T}y,\quad
     u'=P_{W'}^{\mathsf T}u,\quad
     \|u\|_\infty\le mJM .
\end{equation}
Indeed $P_W P_{W'}=P_{W'}$, and
$P_W^{\mathsf T}y=P_W^{\mathsf T}d/\kappa$.
This last equality is an estimate and an identity in the proof.
No division by $\kappa$ is needed in the real computation.

\subsection{Where to stop}

Use the threshold
\[
           T=4 L\kappa_* B,\qquad
           q=2^{b+16+\lceil\log_2(m+1)\rceil}.
\]
Take $m$ stages. At a continuing stage require $M>T$.
At a stop require $M\le2T$ and leave all remaining stages
unchanged. We give a circuit with this overlap shortly.
If all $m$ stages continue we have $W=0$. Thus in either case
the final $M$ is at most $2T$. Round the final $d$ to a vector
$e$ with denominator $q$ and
$\|d-e\|_\infty\le2/q$.
All the quantities bounding integers in this construction
have bit length polynomial in $m,b$.

On each continuation~\eqref{eq:decisive} says that any two
words tied on all earlier rows and separated by the new row
have a true score gap greater than $B$, in the indicated
order. Within the final ties the change of score is still
given by~\eqref{eq:second}, or to high accuracy by $e/\kappa$.
There has been no need to specify a set of words.

\section{A circuit with reliable and unreliable trials}
\label{sec:guards}

This part is independent of the family. We use maximum,
addition and subtraction on real logarithms, with constants
zero and one. Large fixed integers are supplied by doubling.
For $a\ge0$ put $[v]_a=\min(a,\max(0,v))$.

\subsection{One shift for an entire trial}

We use the simultaneous shift bound of Lemma~\ref{lem:shifts}
with the last coordinate of the input set to one.
Fix a dimension $r_0$
and a bound $H_0\ge1$ on the magnitude of integer coefficients.
Put
\[
  D_0=(2(r_0+1)H_0+1)^{r_0},\quad L_0=(r_0+1)D_0 ,
\]
and take $C$ the first power of two greater than $4L_0^4$.
Use $D_t=C^t$ for $1\le t\le N_0=2r_0^2+1$.
For every fixed real vector of dimension $r_0$, a strict
majority of these trials have the following property for
\emph{every} pair of positive evaluations $a,c$ of the bounded
integer forms:
\begin{equation}\label{eq:good}
                 D_t a<c/2\quad\text{or}\quad D_t a>2c .
\end{equation}
The strict majority can depend on the input. The forms can
depend on all previous outcomes on a trial.

Indeed, put $\rho_t=1/D_t$. A violation of~\eqref{eq:good}
is precisely the ambiguity $\rho_t/2\le a/c\le2\rho_t$ of
Lemma~\ref{lem:shifts}, with dimension $r_0$ and height $H_0$.
There are at most $r_0^2$ such shifts, even if the offending
pair differs from trial to trial.

\subsection{Bits, comparisons and penalties}

At amplitude $M$ use $0,M$ as bits. The Boolean operations
AND, OR and NOT are minimum, maximum and $a\mapsto M-a$.
For $|v|\le M$ use $[v]_a-[-v]_a$ to select $v$ on a true
bit $a$ and zero otherwise. To select a quantity of size at
most $mJM$, use $mJa$ instead of $a$. To multiply by an integer
encoded in bits, select before applying binary place weights,
and subtract negative contributions. Thus all integer matrix
updates in Section~\ref{sec:read} can be performed. Transfer
state bits to the next amplitude by $\min(M',mG_*a)$.
Select the identity update in bits on a stop. A fixed
polynomial time bound for the digital subroutines, with default
bits on unused calls, suffices.

Here are explicit comparisons, each accompanied by a nonnegative
penalty $g$. For rounding $d_i/M$, compare $Dd_i/M$ against
$j+1/D_t$. Put $z=D_t(Dd_i-jM)$ and use
\begin{equation}\label{eq:bit}
      [2(z-M)]_M,\qquad
      g=\min\{[2z-M]_M,[4M-2z]_M\}.
\end{equation}
The penalty is zero if $z\le M/2$ or $z\ge2M$.
Whenever the bit is strictly between zero and $M$, we have
$M<z<3M/2$, so $g=M$. On a saturated result the Boolean
answer to the strict comparison is correct. Use a binary
search with endpoints $-D-1,D+1$ and return one more than
the last exceeded integer threshold index. This has error
at most two before division by $D$. The product $jM$ can
be formed in bits at the current amplitude.
Use the same comparison at the end with $q d_i$,
unit amplitude, and indices between $-2Tq-2$ and $2Tq+2$.

For the continuation test put $z=D_t(M-T)$ and use
\begin{equation}\label{eq:continue}
          [8(z-T)]_M,\qquad
          g=\min\{[8z-4T]_M,[8T-4z]_M\}.
\end{equation}
The penalty is zero for $z\le T/2$ or $z\ge2T$.
If the bit is fractional then $T<z<T+M/8$, and
$M\le T+z$ gives $z<9T/7$ and $M<16T/7$.
Both clipped terms then equal $M$. A saturated one requires
$M>T$ and a saturated zero gives $M\le2T$.
One can simply repeat the test on the unchanged state
after a stop.

\subsection{Uniform bounds on the trials}

Use $r_0=m+1$ and the vector $(y,1)$ for~\eqref{eq:good}.
Before any fractional comparison each $d_i$ is an integer
linear form on $y$ with coefficients of magnitude at most
$\kappa_*$, by the projection formula. The amplitude $M$
is either one or a signed $d_i$. All unshifted forms in
\eqref{eq:bit} and~\eqref{eq:continue} therefore fit, for example,
\[
            H_0=(2D+3)\kappa_*+2T+q(\kappa_*+2T)+10 .
\]
This choice precedes the choice of shifts. In particular
it does not involve any $D_t$. Induction now shows that every
trial with~\eqref{eq:good} has all comparisons saturated and
penalty sum zero. This also covers any unused rounding after
a stop, since $|d_i|\le M$. Denote the sum of all penalties
on trial $t$ by $g_t$.

Call any trial with all comparisons saturated valid. Such a trial
satisfies Section~\ref{sec:read} even if $g_t>0$.
If a first fractional comparison occurs in stage $i$, put
$M_*=M_i$, its amplitude at entry to that stage. For a first
fractional comparison in the final unit rounding put $M_*=1$.
In both cases
\begin{equation}\label{eq:bad}
                          g_t\ge M_*\ge1 .
\end{equation}
All completed stages before this first one are correct.

Let $h$ bound the number of gates of the real calculation
through all these trials after expanding the fixed integer
multiples. Store each $u_i$ at entry to stage $i$, before
its update. After a first fractional comparison at stage $i$,
\begin{equation}\label{eq:tail}
   \|u_j\|_\infty\le 2^h mJ M_* \qquad (i\le j\le m).
\end{equation}
Indeed subsequent stages need only the entry state of stage
$i$, the constant one, and their own intermediate gates.
The input $y$ is used only to initialize the process. At this
entry the residuals and the bits of the state have magnitude
at most $mJ M_*$. Each primitive gate at most doubles the
largest absolute value. No correctness property of the subsequent
Boolean computations is being assumed. When the failure is
in the final rounding there are no subsequent $u_j$.

\section{What information about the witnesses is used?}
\label{sec:decoding}

The lexicographic objective below uses the same priority principle as
Barez~\cite[Lemmas 4.3 and 4.7]{Barez}. Here we evaluate two
successive optimizers at the same amplitude to control the later
approximation error.

The real circuit so far is the same for every family. The
following digital functions are the family-dependent inputs of
Theorem~\ref{th:uni}. They have fixed-length input and output
fields. A Boolean implementation can use any answers outside
the specified valid data.

\subsection{Integer optimizers at the current stage}

Fix a deterministic rule for choosing a maximizing member of
$F$, for example lexicographically largest. At zero objective
obtain $v_0$ by this rule. For a list of rows $r_1,\ldots,r_j$
let
\[
  W_0=4m(L+1)+4,\qquad
  z_j=\sum_{a=1}^j W_0^{j-a}r_a,\qquad z_0=0 .
\]
This objective orders the words first by their score on $r_1$,
then on $r_2$ and so on. Indeed the first nonzero score
difference has integer magnitude at least one, and lower
places contribute less than half its place value.
An optimizer can be recovered from integer values of $h_F$
by using the objective $2^m z_j+(2^{m-1},\ldots,1)$
and reading the nonnegative remainder modulo $2^m$.
All input lengths are polynomial in $m$.

At each stage $i$ compute the two optimizers $v_{i-1},v_i$
for the list before and after the potential append, using
the same tie rule throughout. If no row is added the optimizers
agree. The digits of \emph{both} lists are supplied at amplitude
$M_i$ of that stage, before transfer to the next amplitude.
These optimizers are a digital output, never a part of the
state used by the real circuit.

On a valid prefix, both words agree in score on every preceding
row. Thus $v_i-v_{i-1}$ lies in the preceding kernel, and
\begin{equation}\label{eq:telescope}
        y\cdot v_j
          = y\cdot v_0+\sum_{i=1}^{j} u_i\cdot(v_i-v_{i-1})
                     \qquad (0\le j\le m)
\end{equation}
through that prefix. The identity uses the integer projection
in~\eqref{eq:second}. Each term uses only numbers on the scale
of that stage, even when the individual $y_i$ themselves are
much larger.

\subsection{A final, bounded correction}

Use as final inputs the full list and $\kappa$ transferred to
unit amplitude and the approximation $e$. Let $z$ be the final
integer objective above, and let $F_*$ be its maximizers.
The word $v_m$ is computed again from the list. Every
$w\notin F_*$ has
\[
                         y\cdot(w-v_m)<-B
\]
by the first row separating it from $v_m$ and~\eqref{eq:decisive}.
Every $w\in F_*$ has $y\cdot(w-v_m)=(d/\kappa)\cdot(w-v_m)$
with final $\|d\|_\infty\le2T$.
Consequently
\[
        E=f_F(y)-v_m\cdot y\in[0,m+2mT].
\]

Round $e/\kappa$ digitally to a dyadic $\tilde e$ with
denominator $q$ and coordinate errors at most $1/q$. Form
\[
        y'=(B+m(2T+1)+1)z+\tilde e .
\]
The bound $\|\tilde e\|_\infty\le2T+1$ and the integer
gap for $z$ give $y'\cdot(w-v_m)\le-B$ outside $F_*$.
On $F_*$ the two relative scores differ by at most $3m/q$.
For either input deleting the outside terms from the relative
sum changes its log by at most $2^{m-B}/\ln 2$, since the
self term is one. On retained words the change in the log
of the sum is at most the maximum change in a relative score.
Thus
\[
           |f_F(y')-v_m\cdot y'-E|
                    \le 3m/q+2^{m-B+1}/\ln 2 <\eta .
\]
All coordinates of $y'$ have only polynomially many bits
in $m,b$, including both integer and fractional places.

The digital function returns the bits of a nonnegative dyadic
$\widehat E$. Evaluate $f_F(y')$ within $\eta$, subtract
$v_m\cdot y'$ in bits, clip to $[0,m+2mT]$ and round at
$b+12$ fractional places. Then
\begin{equation}\label{eq:errE}
                        |\widehat E-E|\le 3\eta .
\end{equation}
Use a fixed field large enough for this interval. If $w_j$
are the positive binary place values of that entire field,
including fractional positions, we may use the bound
\[
                   \sum_j w_j\le C_E=4(m+2mT+1).
\]
The bound holds for every possible bit string, including a
malformed output from an unreliable trial.

\begin{corollary}[One short objective for all families on a valid trial]\label{cor:shortall}
On each valid trial the same dyadic vector $y'$ works simultaneously
for every nonempty $F$ of this dimension. Both the change in
$f_F-h_F$ and the total variation distance of the normalized
witness laws defined in Section~\ref{sec:finite} are less than $\eta$.
\end{corollary}
\begin{proof}
The rows, $z,\kappa,e$ and the rounding of $e/\kappa$ use no
information about $F$. For each $F$ the argument above bounds
the relative log sum change by $3m/q+2^{m-B+1}/\ln 2$.
The relative maximum changes by at most $3m/q$, since the
discarded scores are negative and the reference score is zero.
The sum of these bounds is less than $\eta$. Conditioning either
law on $F_*$ costs at most $2^{m-B}$ in total variation.
On $F_*$ the ratio of the two conditional masses at any point
lies between $2^{-6m/q}$ and $2^{6m/q}$, by comparing the
individual weights and then their normalizers. Thus the
distance is at most $2^{m-B+1}+2^{6m/q}-1<\eta$, using
$2^x-1\le x$ for $0\le x\le1$. The argument holds on a
trial selected independently of the family.
\end{proof}

\medskip
\noindent\field{Sizes}
The Boolean calculations in the theorem mean the two optimizers
at a stage and the final function just described, including
their elementary bit processing. Their input and output field
lengths have common polynomial bounds independent of $F$.
Their definitions require no time bound for the first
assertion of the theorem. For the second assertion one may
supply any Boolean circuits of size at most $s$ computing them
with the indicated accuracies. One can equivalently start
with efficient digital log evaluation at the required precisions
and sufficiently large polynomial input lengths.
The scaling by $2m+4$ in Section~\ref{sec:forward} recovers exact
integer optimization from log error $1/2$. The tie rule above
then recovers the word with polynomial overhead.

\section{Positive arithmetic with one fixed list of inputs}
\label{sec:odds}

We will approximate $1/Z_F$ by a ratio $N_F/S$ in which $S$
is fixed. We absorb $1/S$ into the fixed inputs below.
All calculations forming $N_F/S$ will use only
addition and multiplication of a common list of positive
rational functions and the constant one. These rational
functions will be called the inputs to this last calculation.

Choose a polynomial bound $N\ge2$ in $m,b$ exceeding the
number of trials, all the digital input and output field
lengths together over every stage and trial, and the total
number of factors to be multiplied below. These fields and
counts are known from the construction and independent of $F$
and the size $s$ of a supplied program. Increase $h$ if
necessary to include the tropical outputs $2a-M$ for every
supplied input bit $a$ at its own amplitude $M$.
Use
\[
 \delta=\eta/(100 N),\qquad
 A_1=mJ+C_E+b+50+4\lceil\log_2 N\rceil .
\]

\subsection{Probability pairs for the bits}

For each supplied bit at amplitude $M$, including unit amplitude
for the last digital function, form two positive functions
$p_1,p_0$ with $p_1+p_0=1$. At an actual bit $a=0$ or $M$,
the mass on its wrong value will be at most $2^{-A_1 M}$.
The construction is deterministic. Probability is a convenient
way of describing a pair of numbers.

For a tropical wire $v$ we can generate a positive rational
function whose base-two log approximates $J_0v$ with absolute
error at most $2^h-1$, where $J_0=2^{h+1}+A_1$.
Replace $y_i$ by $X_i^{J_0}$, the tropical constants zero and
one by $1$ and $2^{J_0}$, addition and subtraction by product
and quotient, and maximum by ordinary addition. At depth $j$
the log error is at most $2^j-1$ since a log sum differs from
a maximum by at most one. Repeated squaring supplies the large
powers. For $v=2a-M$ use this function $R$ as the odds and put
\[
                         p_1=\frac{R}{1+R},\qquad
                         p_0=\frac1{1+R}.
\]
At either true bit, $|v|=M\ge1$ and the log odds have correct
sign and magnitude at least $A_1M$. At every other input both
numbers are still positive with sum one.

\medskip
\noindent\field{Making the base independent of circuit size}
Before any digital calculation, amplify each pair by taking a
majority of $2s+1$ copies. Its one output is
\[
   \sum_{j=s+1}^{2s+1}\binom{2s+1}{j}p_1^j p_0^{2s+1-j}.
\]
Use the complementary range for zero. These are homogeneous
polynomials of degree $2s+1$ and still sum to one.
At a true bit the error probability is at most
$2^{2s+1-(s+1)A_1 M}\le 2^{-(A_1+s)M}$.
The polynomial taking a majority depends on $s$. The supplied
rational functions $p_1,p_0$ themselves are unchanged.

Provide each digital output bit by its own pair. There are two
ways to do this.
\begin{enumerate}
\item For any Boolean function on $\ell$ bits, sum over all
input strings giving output one, multiplying the corresponding
$\ell$ input probabilities in each term. Do the same for zero.
The terms partition a probability space. These polynomials
have degree at most $\ell$ in the amplified pairs, irrespective
of the number of terms.
\item With a size-$s$ Boolean circuit, swap the rails at NOT
and for AND of two pairs $(p_1,p_0)$ and $(q_1,q_0)$ use
\[
                    (p_1 q_1,\ p_0+p_1 q_0).
\]
Use De Morgan's rule for OR, or the symmetric formula. Each
pair again sums to one. The degree in the amplified
pairs is at most $2^s$ since
each binary step at most doubles the degree. The size is
linear in the Boolean circuit size, allowing sharing.
\end{enumerate}
Boolean constants use the corresponding pair with one entry
zero. An identically zero polynomial can always be omitted
by simplifying the operations that involve it. No negative
coefficient is needed.

When all input bits to a digital function are actual bits
at the same amplitude $M$, the error mass at any output is
at most
\begin{equation}\label{eq:mass}
                       (N+2^s)\,2^{-(A_1+s) M}.
\end{equation}
For the truth table this follows by the union bound. For the
circuit the error at a gate is at most the sum of the two
input errors, as follows directly from the formulas. The
circuit method is \emph{not} required to give the distribution
of the outputs under one common random input. That stronger
claim would fail with repeated uses of a bit.

\subsection{Real factors used in the value}

The other fixed inputs include $X_j^{-1}$ and $X_j$, and
positive approximations to $2^{\pm u_{i,j}}$ and $2^{-w_j}$
with log error at most $\delta$. Here $u_{i,j}$ is a coordinate
of~\eqref{eq:second} on a particular trial, and $w_j$ is a
binary place of the correction. We also include, for each
trial, a positive weight $W_t$ with
\begin{equation}\label{eq:weight}
       |\log_2 W_t+A_2 g_t|\le\delta,\qquad
       A_2=C_*+b+30+\lceil\log_2 N\rceil,\qquad
       C_*=2^{h+5}(m+1)^3J+2C_E+10 .
\end{equation}
These fixed inputs are independent of the digital functions
and the budget $s$.

To construct the real factors, apply~\eqref{eq:smooth} at each
maximum. As in Section~\ref{sec:forward}, this adds at most $3/P$
to the local log error for $P\ge2$, and each gate amplifies
incoming errors by at most two.
For a tropical circuit of depth $l$ use a power of two
$P\ge 3\cdot 2^{l+2}/\delta$. This uses polynomially many gates
even for the log weight $-A_2 g_t$, since
$\log_2 A_2$ is polynomial and its multiplication is first
expanded by doubling. For the fractional binary places,
approximate $2^{-w_j}$ by a positive dyadic with the stated
log accuracy using the series in Section~\ref{sec:bitops}. Integer powers here only need doubling or
repeated squaring and positive division. Every constant
supplied directly has polynomial binary length.

For a digital bit with output pair $(p_1,p_0)$ and a requested
log contribution $a$ when true, use the factor
\begin{equation}\label{eq:mixture}
                           p_0+p_1 V,\qquad
                    |\log_2 V-a|\le\delta ,
\end{equation}
with the corresponding fixed input $V$.
On a correct prefix the stage contribution has
$|a|\le mJM$ at amplitude $M$. The correction contribution
has $|a|\le C_E$ at amplitude one.
Dividing~\eqref{eq:mixture} by the intended choice $1$ or $V$
gives a relative error at most
\[
       (N+2^s)2^{-(A_1+s)M}\big(1+2^{(mJ+C_E)M+\delta}\big)
                                \le\delta .
\]
This holds even when the intended factor is very small.
The resulting absolute log error including that of $V$ is
at most $4\delta$, using the derivative of $\log_2$ on
$[1/2,3/2]$. At arbitrary inputs, regardless of correctness of
the bits, the mixture is always between $1$ and $V$.

\subsection{The output and a bound on every failed trial}

The zero-objective optimizer $v_0$ is fixed once $F$ is known.
It can be obtained by evaluating its digital circuit on constant
data. On each trial form the following product $A_t$.
Start with $X^{-v_0}$, using the fixed inverse variables.
For each coordinate of each stage use~\eqref{eq:mixture} twice,
with $a=u_{i,j}$ for the old witness bit and $a=-u_{i,j}$
for the new one. Use the same rule with $a=-w_j$ for each
correction bit. On a valid trial~\eqref{eq:telescope},
\eqref{eq:errE} and the preceding estimates give
\begin{equation}\label{eq:valid}
             |\log_2(A_t Z_F)|\le3\eta+4N\delta<4\eta .
\end{equation}
No witness bit was selected by a mixture against the original
unbounded coordinate $y_j$.

For a first fractional comparison at stage $i$, the product strictly before
that stage has log within $4N\delta$ of $-v_{i-1}\cdot y$.
Every word outside the preceding lexicographic maximizing set
scores less than $v_{i-1}$ by~\eqref{eq:decisive}. Within that
set the differences are evaluated by the entry vector $u_i$.
Consequently
\[
             0\le f_F(y)-v_{i-1}\cdot y
                            \le m+m^2J M_* .
\]
All later factors, starting with the two per coordinate of
stage $i$, are bounded in absolute log by the endpoint bounds
in~\eqref{eq:tail} plus $\delta$, with at most $2m^2$
such factors. The correction contributes at most $C_E+N\delta$.
If instead the first error is in the unit rounding,
all stages are correct and the outstanding correction is at
most $m+2mT$. In either case
\[
                     |\log_2(A_t Z_F)|\le C_* M_* .
\]
It follows from~\eqref{eq:bad} and~\eqref{eq:weight} that
on an invalid trial both $W_t$ and $W_t A_t Z_F$ are at
most $2^{-b-29}/N$.

Put $S=\sum_t W_t$ and $N_F=\sum_t W_t A_t$.
There is at least one valid trial with $g_t=0$, so $S\ge2^{-\delta}$.
On valid trials the relative error in~\eqref{eq:valid}
is at most $4\eta$. The sum of both kinds of invalid contributions
is at most $2^{-b-28}$. Thus
\begin{equation}\label{eq:ratio}
                       \left|\frac{N_F Z_F}{S}-1\right|
                                          \le5\eta .
\end{equation}
For the list supplied to the last calculation we take
$W_t/S$ in place of each $W_t$. These are positive rational
functions computed with polynomial overhead, still independent
of both $s$ and $F$. Thus $N_F/S$ uses only additions and
multiplications on the supplied list. This completes the error
calculation on the entire positive orthant.

\section{Clearing the fixed inputs and removing common factors}
\label{sec:clear}

\subsection{One common polynomial for both evaluation methods}

Write the common list of positive rational inputs in
Section~\ref{sec:odds} as $A_j/B_j$ by carrying numerator
and denominator pairs at every gate. For example, a sum
of $a/b$ and $c/d$ is represented by $(ad+bc,bd)$ and
division by $(ad,bc)$. The resulting monotone polynomial
circuits have polynomial size by sharing. Let
\[
          U=\prod_j B_j,\qquad
          V_j=A_j\prod_{i\ne j}B_i .
\]
Thus every supplied function is $V_j/U$. These are all
fixed before specifying the family.

For an expression in the supplied functions assign degree
one to each such input and zero to the constant one.
At a sum take the larger degree, at a product their sum.
The two probability constructions have degree at most $(2s+1)N$
and $(2s+1)2^s$ respectively in these inputs. By counting factors
in the products $A_t$ and adding the trial weight,
\[
                     R_*=(N+2)\big((2s+1)(N+2^s)+2\big),\qquad
       r_0(m,b,s)=\lceil\log_2 R_*\rceil
\]
give an upper bound $R_*$ for the degree of $N_F/S$ in the
fixed inputs, even if the truth tables require exponentially
many terms. Take any $r\ge r_0(m,b,s)$.

For a gate of assigned degree $a$ compute its value times
$U^a$. At a product simply multiply. At a sum bring the
two degrees to the same value by multiplying by the
required power of $U$. Finally increase the output degree
in this rule to $2^r$. Binary powering costs polynomial
size since every power has a polynomial number of bits.
We get two positive polynomials
\begin{equation}\label{eq:raw}
                    P'=U^{2^r},\qquad Q'=U^{2^r}(N_F/S) .
\end{equation}
The circuit for $P'$ is uniformly constructible in time
polynomial in $m,b,s,r$, independently of the family.
The same is true of $Q'$ given the programs in the theorem.
For arbitrary families the truth table computation has at most
exponential size in a polynomial in $m,b,s,r$ and polynomial
depth, using balanced sums and products. In particular all
degrees are at most $2^{\operatorname{poly}(m,b,s,r)}$.

\subsection{Coordinate factors}

Write $\nu(G)$ for the vector of minimum coordinate exponents
of a nonzero polynomial. For positive polynomials it is computed
by vector addition at products and coordinatewise minimum at
sums. Given a monotone circuit we can obtain one for
$G/X^{\nu(G)}$ by using the stripped polynomials at every gate.
For a sum, multiply each stripped child by the monomial
of its excess over the parent's minimum vector before adding.
The powers have polynomial bit length for the circuits above.
One can also find a monomial of a positive output by choosing
one summand at each addition and adding exponents at products.
All these operations have polynomial overhead for the
efficient construction.

By~\eqref{eq:ratio}, sending one variable towards zero shows
$\nu(P')=\nu(Q')+a_F$. Thus
\[
            P_{m,b}=U/X^{\nu(U)},\quad
            P_{m,b}^{2^r}=P'/X^{\nu(P')}, \qquad Q^0=Q'/X^{\nu(Q')}
\]
give the same quotient as in~\eqref{eq:raw} when the stripped power
is multiplied by $X^{a_F}$. The coordinate minima $a_F$ can
be obtained by integer optimization, or from the coordinate
minima of these raw polynomials when the circuits are available.
In particular $P_{m,b}$ remains independent of $F$, $s$ and $r$.

\subsection{A deterministic perturbation giving coprimality}

We explain how to choose a perturbation with a short circuit.
This step avoids any need to factor a polynomial or to choose
a generic constant by a nonuniform argument.

Let $P^0=X^{a_F}P_{m,b}^{2^r}$. Take a monomial $X^u$ of $Q^0$
and put
\[
                         Q_F=Q^0+t X^u .
\]
For $t>0$ the coordinate minima of $Q_F$ remain zero.
We give an explicit way to choose $t$ so that it changes
$Q^0$ by at most a factor $1+\eta$ everywhere positive and
introduces no common nonconstant factor with $P^0$.

\medskip
\noindent\field{Why any positive perturbation works for this construction}
In fact we have spare degree when clearing. Put
$H=(2s+1)(N+2^s)$. Each mixture has degree at most $H+1$ in
the supplied inputs. There are at most $N$ factors per trial,
including any initial inverse variables. The weight $W_t$ and
the input $1/S$ cost one more each. Hence the assigned degree
is at most $2+N(H+1)<R_*\le 2^r$.
By the final increase of degree, $U$ divides $Q'$.
Removing the coordinate monomials therefore leaves $P_{m,b}$
as a divisor of $Q^0$. Indeed coordinate minima add under
multiplication. Any irreducible noncoordinate factor common
to $P^0$ and $Q_F$ would now divide $Q^0$ and hence $tX^u$,
which is impossible for $t\ne0$. Coordinate factors are
already excluded by the minima of $Q_F$.
Thus only the size of the perturbation needs attention here.

\medskip
\noindent\field{A height bound that also works without spare degree}
We give a more general choice that only needs the degree and
coefficient bounds, even if divisibility before perturbation
is unavailable.

Choose an integer $l\ge m+b+10$ of magnitude polynomial in $m,b,s,r$
so that with $D_*=2^l$ both degrees are less than $D_*$,
and each of $P^0,Q^0$ has a common positive integer coefficient
denominator at most $2^{D_*}$ and integer numerators of
magnitude at most $2^{D_*}$. Such bounds are computable using
circuit parameters alone. For instance, for a circuit of
depth $h_0$, the unfolded expression has at most $2^{h_0}$
leaves. If each rational constant has at most $l_0$ bits,
the product of all leaf denominators clears the polynomial,
and the base-two log at the all-ones input is at most
$2^{h_0}(l_0+1)$. Positivity bounds each individual coefficient
by that value before taking the log. Thus one may use
$l=m+b+20+h_0+\lceil\log_2(l_0+2)\rceil$ with $h_0$ an
upper bound on the depths after stripping. The truth table
version has a polynomial depth bound too.

Use the substitution
\[
                    X_i=Y^{(D_*+1)^{i-1}}\quad(1\le i\le m),
            \qquad M_0=(D_*+1)^m .
\]
It separates monomials with the indicated coordinate bounds
and gives univariate degrees below $M_0$. Every factor has
coordinate degrees at most those of its product.
A common factor other than a monomial would therefore give
a nonmonomial univariate common factor and a nonzero complex
root $\xi$. Monomial common factors have already been excluded.

Clear the coefficient denominator of the image of $P^0$
and remove any initial power of $Y$. Let $a,c$ be the
nonzero integer leading and constant coefficients of the
resulting polynomial. If it is constant, no such root exists.
Otherwise $a\xi$ and $c/\xi$ are algebraic integers. Indeed
multiplying a root by the leading coefficient gives a root
of a monic integer polynomial by rescaling the equation, and
the reciprocal uses the reversed coefficients.

Write $d_0$ for the coefficient denominator of the image of
$Q^0$, which we denote by $Q^0(Y)$. If $X^u$ maps to $Y^j$,
then
\[
                     t=-Q^0(\xi)\xi^{-j}.
\]
It follows term by term that $d_0(ac)^{M_0} t$ is an algebraic
integer. The algebraic integers form a ring and a rational
algebraic integer is an integer. Here one can also see the
first assertion by using the finite integer module spanned by
products of powers below the degrees of the two monic equations.
It contains one and is preserved by multiplication by the
displayed expression, giving a monic equation by the determinant
identity. A reduced rational root of a monic integer polynomial
has denominator one.

Consequently any rational $t$ causing a common factor has
denominator at most $2^{(1+2M_0)D_*}$. Use
\[
               t=2^{-J_*},\qquad J_*=(3+2M_0)D_*+b+20.
\]
Repeated squaring from $1/2$ and multiplication according to
the binary digits of $J_*$ use polynomially many gates.
The chosen coefficient of $Q^0$ is at least $2^{-D_*}$.
Hence $0<tX^u\le\eta Q^0(X)$ on all positive inputs.
From~\eqref{eq:ratio} the relative error in
$Q_F Z_F/P^0$ is at most $7\eta$, and the absolute log error
is at most $21\eta<2^{-b}$. This proves~\eqref{eq:common}
and the coprime version for arbitrary $a_F$. To use the
single numerator $X^{\mathbf1}P_{m,b}^{2^r}$ across all minima,
multiply the denominator also by $X^{\mathbf1-a_F}$.
This proves Theorem~\ref{th:uni}.

\subsection{Recovering the first conversion}

For either precision parameter $p\in\{b,2^b\}$, suppose the digital
cost is polynomial in $m,L,p$. Section~\ref{sec:decoding} uses input
lengths polynomial in $m,b$, log accuracy $2^{-b-12}$ for the bounded
correction and constant accuracy for integer optimization. The extra
twelve bits change the cost by at most a polynomial factor in each
regime. We may thus take $s$ polynomial in $m,p$ and
$r=r_0(m,b,s)$, also polynomial in $m,p$. Repeated squaring and
the coordinate adjustment in Theorem~\ref{th:uni} give the required
circuit with one final division. In the nonuniform case the same
size calculation uses the supplied Boolean circuits directly.
This second proof of the forward implication adds a restriction on
how the numerator may depend on the witness set. The reverse
implication still uses the normalization in Section~\ref{sec:lift}.

\section{Decision and geometry with a fixed base}
\label{sec:lower}

For the SAT family in~\eqref{eq:code}, Theorem~\ref{th:classes}
characterizes the existence of an efficient approximation.
Theorem~\ref{th:uni} now lets us prescribe the numerator and ask
only for the monotone circuit computing a coprime denominator.

\begin{corollary}[The decision target]\label{cor:decision}
Let $F_m$ be the encoded SAT family of~\eqref{eq:code},
with the all-zero dummy. Then $\mathsf P=\mathsf{NP}$ holds
if and only if there are an integer $k\ge1$ and a polynomial-time
uniform family of monotone circuits for positive polynomials
$Q_m$ with
\[
 \gcd(P_{m,1},Q_m)=1,\qquad
     \tfrac12 Z_{F_m}(X)\le
       \frac{P_{m,1}(X)^{\,2^{(m+2)^k}}}{Q_m(X)}
                         \le 2 Z_{F_m}(X)
                       \quad (X>0).
\]
The same conclusion holds for the joint family of Study~006~\cite{Study006}
after giving the numerator its indicated coordinate monomial,
if needed. No bound on reduced denominator degree is imposed.
\end{corollary}

\begin{proof}
Assume $\mathsf P=\mathsf{NP}$. Section~\ref{sec:classes} gives digital
log evaluation for every polynomial-time membership sequence
at cost polynomial in dimension, input bit length and reciprocal
accuracy. Only constant log accuracy is needed for $b=1$,
including the guard places of Section~\ref{sec:decoding}.
The input lengths there are polynomial. Integer optimization
follows either by rounding or by existential threshold tests.
The Boolean circuits for these algorithms have a uniform
size bound $s=(m+2)^{k_0}$ for some fixed $k_0$.
Choose $k$ so that $r=(m+2)^k\ge r_0(m,1,s)$ in every dimension.
Theorem~\ref{th:uni}
therefore gives a uniform monotone circuit for the coprime
denominator. All the input strings, the bit precisions and
the sizes of the fixed circuits have been set before evaluating
at any real prices.

Conversely, computing the common numerator and the supplied
denominator and dividing once gives a uniform positive rational
circuit of polynomial size. The limit of log values divided by
$t$ on $X=2^{ty}$ gives a signed tropical circuit for $h_{F_m}$.
Maximizing the objective that fixes the coded instance and
rewards acceptance decides SAT exactly, as in
Section~\ref{sec:finitefactor} or, for the other family,
Study~006~\cite[Section 5.2]{Study006}.
All integers evaluated have polynomial bit length and one
fixed deterministic clock $(|x|+2)^k$ can absorb the overhead.
This also handles rejection of invalid input encodings.
\end{proof}

\subsection{An exact monotone support problem with one fixed base}
\label{sec:tropical}

There is an exact version of the corollary which dispenses
with approximation in its statement. Use $P_m=P_{m,1}$
and write $U_m$ for its Newton polytope. A monotone tropical
circuit below uses only maximum and addition on the input
coordinates and zero. The fixed base has such a circuit for
$h_{U_m}$ by replacing addition and multiplication in its
monotone circuit by maximum and addition.

\begin{proposition}\label{prop:exact}
For the encoded SAT family the following condition is equivalent
to $\mathsf P=\mathsf{NP}$. There is an integer $k\ge1$ and
a uniform family of polynomial-size monotone tropical circuits
computing, on \emph{every} real vector $y$,
\begin{equation}\label{eq:tropical}
              2^{(m+2)^k} h_{U_m}(y)-h_{F_m}(y).
\end{equation}
The subtraction in this expression specifies the target.
The circuit for it has no subtraction gates.
\end{proposition}
\begin{proof}
If the decision equality holds, use the monotone denominator
of Corollary~\ref{cor:decision}. Its support function is
exactly~\eqref{eq:tropical} by taking logarithmic limits.
In the reverse direction, evaluate the indicated circuit
and the scaled base on the integer objective encoding an
instance. Their difference gives $h_{F_m}$ exactly. Computing
the large integer multiple requires only $(m+2)^k$ doublings.
All intermediate bit lengths are polynomial.
\end{proof}

More generally, for a sequence with coordinate minima zero,
the analogous condition is equivalent to efficient integer
linear optimization on that sequence. For the forward
construction use only the integer optimizers of
Section~\ref{sec:decoding} and set the correction to zero
by a constant digital circuit. On any valid trial the absolute
log error is now at most $m+2mT+1$ by the bound on $E$.
The estimates on invalid trials still hold. At least one
valid trial has weight at least $2^{-\delta}$, and the total
weight is at most $N2^\delta$. Thus the ratio obtained after
clearing is within a \emph{finite} factor depending only on
dimension, which is enough for its exact support function.
Keep the same supplied list, even for the ignored correction.
The elementary coordinate stripping and the choice of a
sufficiently large polynomial exponent are unchanged.
The reverse implication evaluates the signed difference on
integer inputs of arbitrary binary length. Time is polynomial
also in that length. All the implications have separate
nonuniform size versions by the same arguments.

\subsection{All binary polytopes as summands without dilation}\label{sec:summand}

\begin{proposition}[A common Newton polytope]\label{prop:summand}
For each nonempty $F\subseteq\{0,1\}^m$ there is a lattice polytope
$V_F$ such that
\[
                     U_m=\operatorname{conv}(F)+V_F .
\]
The support function of $U_m$ has a uniform polynomial-size
monotone tropical circuit. No size bound for $V_F$ is required.
\end{proposition}
\begin{proof}
The circuit follows from the construction of $P_{m,1}$ in
Theorem~\ref{th:uni} by replacing sums and products by maxima and
sums. Let $R_F$ be the Newton polytope of the corresponding $Q_F$
for a sufficiently large $r$. Substituting $X=2^{ty}$, dividing
the logarithm of the approximation by $t$ and sending $t$ to
infinity gives
\[
      a_F\cdot y+2^r h_{U_m}(y)=h_F(y)+h_{R_F}(y).
\]
In fact each log polynomial divided by $t$ tends to the maximum
of the scalar products of its exponents with $y$, and the bounded
log error vanishes. Hence $2^r h_{U_m}-h_F$ is convex.
On every open region of linearity of
$h_{U_m}$, $h_F$ is therefore both convex and concave, hence
linear there. Now take two adjacent full-dimensional regions.
If the gradients of $h_F$ change, their difference $v$ is a
nonzero binary-vector difference. Continuity forces the gradient
change of $h_{U_m}$ to be parallel to $v$ and convexity gives
the same orientation. The change is an integer multiple of
$v$ since both gradients are integral and $v$ has a coordinate
equal to one or minus one. Its multiplier is at least one.
Thus $h_{U_m}-h_F$ still has nonnegative slope change across
every wall. It is convex on every generic line by crossing the
walls one at a time, hence convex on all lines by continuity.
Its finitely many integer gradients generate the claimed
polytope, since a convex homogeneous piecewise linear function
is the maximum of its linear pieces. Taking $V_F$ to be the
convex hull of these gradients gives the stated equality of
polytopes, since support functions add under Minkowski addition
and determine a compact convex set.
\end{proof}

In particular, on every hyperplane $v\cdot y=0$ with nonzero
$v\in\{-1,0,1\}^m$, $h_{U_m}$ must be nonlinear in every
neighborhood. Apply the result to the two binary words with
difference $v$. The entire collection of these hyperplanes
is thus present in the regions of a single polynomial-size
monotone tropical circuit. This explains why counting necessary
ties in the numerator alone encounters a difficulty here.

\subsection{What remains open}

\noindent\field{Degree}
Theorem~\ref{th:main} has no small-degree guarantee.
For an explicit sequence with restrictions on the degrees
in any representation with a small monotone numerator circuit,
see Study~006~\cite[Theorem 1.1]{Study006}. That bound concerns the displayed
polynomials. Cancelling common factors can change the monotone
complexity of the numerator.

For the SAT family~\eqref{eq:code}, any uniform polynomial-size
approximation within a finite factor would decide SAT by
Section~\ref{sec:finitefactor}. Conversely, a polynomial-time SAT
algorithm supplies factor-two circuits by Theorem~\ref{th:classes}.
The question therefore remains even when no high precision is
required.

For this family a fixed budget $s=1$ already
precludes a lower bound based only on the size of the reduced
monotone \emph{numerator}. Theorem~\ref{th:uni} gives
one such numerator for every family at a given dimension and precision, with
a possibly very large denominator circuit. The explicit base
and its powers are allowed to have very large degrees.

By Corollary~\ref{cor:decision}, a negative resolution of the
decision question would require excluding, for every $k$,
uniform polynomial-size monotone circuits computing a coprime
polynomial within a factor two of
$P_{m,1}^{2^{(m+2)^k}}/Z_{F_m}$ on all positive prices.
The numerator is explicit, and the denominator would be
reduced. Its degree can be exponential. Bounding the degree
of the reduced denominator as an additional hypothesis
would still leave this question open. A stronger approximation
demand with $b$ growing polynomially in $m$ would involve the
separate exact-counting issue in Theorem~\ref{th:classes}. No high-precision
assumption is needed in Corollary~\ref{cor:decision}.
We have neither a polynomial-time algorithm for SAT nor the
unrestricted lower bound that would rule one out.

\section{Comparison and verification}\label{sec:checksfinal}

\noindent\field{Exact optimization}
Barez~\cite[Theorem 1.3 and Sections 3--6]{Barez} uses short directions,
projected residuals, lexicographic optimization and a majority over
rounding shifts to compute exact support. Even in that construction
the directions can be chosen independently of the witness set. Black et al.~\cite[Theorem 1.1 and Corollary 1.2]{Black} treat homogeneous continuous
piecewise linear functions with bounded integral slopes. Kolman et al.~\cite[Theorems 1.1 and 5.1]{KKT} obtain virtual extended formulations
from efficient optimization. Theorem~\ref{th:exact} is a known result
in the binary case. We give a proof using a face update that can also
be stopped early.

\medskip
\noindent\field{Weighted sums}
In the first construction, Theorem~\ref{th:short}
controls both the sum relative to its largest term and the full
normalized law when witnesses tie or nearly tie. Section~\ref{sec:lift}
uses the former estimate and proves the reverse conversion, including
the case of nonuniform circuits with arbitrary positive constants.
Calafiore et al.~\cite{CGP} treat approximation on compact sets by
differences of log-sum-exp functions. Fomin et al.~\cite{FGK} give
exact subtraction-free constructions for particular polynomials.
Section~\ref{sec:classes} applies Stockmeyer's approximate counting
method~\cite{Stock} to distinguish the two precision costs.

\medskip
\noindent\field{Common numerator}
Corollary~\ref{cor:shortall} supplies a single short objective for
all families on a valid trial. Sections~\ref{sec:odds} and~\ref{sec:clear}
control errors in the reciprocal sum before clearing a common set of
rational inputs. The base is fixed before the Boolean program budget
is supplied, while the power may depend on that budget.
Hrube\v{s}~\cite{Hrubes} studies a universal polynomial in an
additive perturbation problem. Here a power of the fixed polynomial
appears in a ratio on the whole positive orthant, with coprimality
after the coordinate adjustment. A polytope having all binary
polytopes as summands exists simply by adding them all. The
additional conclusion in Proposition~\ref{prop:summand} is that the unpowered base
has a polynomial-size uniform monotone circuit.

\medskip
\noindent\field{Partial Lean verification}
The Lean 4.19.0 project uses Mathlib. In \texttt{ShiftGrid.lean},
\texttt{bounded\_relation}, \texttt{scale\_cover} and
\texttt{simultaneous} prove the integer relation, the scale cover
and the bound on ambiguous shifts in Section~\ref{sec:shift}.
The same file contains
\texttt{WitnessLaw.tv\_transfer}, which gives the total variation
estimate from bounds on the two omitted masses and the ratios of
conditional probabilities. Establishing these hypotheses for
Theorem~\ref{th:short} and Corollary~\ref{cor:shortall} uses the
written arguments.

In \texttt{Guards.lean} the formal results cover the two local
comparison penalties of Section~\ref{sec:guards}, normalization
and the error bound for an AND gate in Section~\ref{sec:odds},
and the degree inequality and conditional prime-divisor argument
in Section~\ref{sec:clear}. The reported axioms across both files
are propositional extensionality, classical choice and quotient
soundness. The circuit constructions, global error estimates,
application to coprimality, complexity equivalences and geometric
result have written proofs. The main theorems have not been fully
formalized.

\medskip
\noindent\field{Finite checks}
The exact-integer program \texttt{code/verify.py} tests all 255
nonempty binary families in dimension three on the 125 objectives
with entries in $[-2,2]\cap\mathbb Z$, along with examples through
dimension six. The tests cover the face updates, ties, projections,
contraction and priority.

An exact-rational implementation in
\texttt{code/verify\_common.py} tested 5,121 ordinary
comparisons, 30,725 continuation tests and 44,574 shifted
searches. Among the latter were 4,466 interruptions by a
fractional comparison. It also checked 77,130 full or partial
runs across the nonempty two-bit families using an independent
small-dimensional row finder. These tests cover local risks
including ties and the order in which the approximations are
applied. The script evaluates the odd majority polynomial
at 192 choices of parameters using exact fractions. It also
tests a variant based on repeated majorities of three and a
two-factor clearing example. These tests do not construct the
full positive circuits.

For general polynomial pairs without the extra divisibility
in Section~\ref{sec:clear}, an arbitrarily small dyadic
perturbation can fail. The polynomials
$1+2x$ and $1+2x+x^k$ for odd $k$ acquire a common root at
$-1/2$ if $2^{-k}$ is added to the second. The explicit
denominator bound in Section~\ref{sec:clear} avoids this
possibility.

\medskip
\noindent\field{Materials and earlier versions}
The \href{https://github.com/bugduino/astra-papers/tree/main/papers/005-weighted-counts}{study directory}
contains the source, reproducible checks, a guide to the Lean statements
and further notes on prior work. This manuscript combines and
supersedes the earlier drafts \emph{From bits to arbitrary weights}
and \emph{One numerator for every witness set}. The two approaches
prove the forward conversion in Theorem~\ref{th:main} under the
same precision budgets.

\end{document}